%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{prlblue}{HTML}{1D4E89}
\definecolor{prlfill}{HTML}{DDE9F5}
\definecolor{prlchar}{HTML}{3A3F47}
\definecolor{prlgray}{HTML}{F1F2F4}
\definecolor{prlcrim}{HTML}{B82626}

\newcommand{\papertitle}{Poisson--Dirichlet Cycles and Coupled Brownian Winding\\[0.14em]
  in Three-Dimensional Random Interchange}
\newcommand{\pdfpapertitle}{Poisson-Dirichlet Cycles and Coupled Brownian Winding in Three-Dimensional Random Interchange}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Poisson-Dirichlet cycle scaling, coupled Brownian-bridge winding trajectories, and macroscopic diffusivity in three-dimensional random interchange},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.34\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.36\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{pdthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{pdrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{pdthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{pdrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.46\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Id}{I_3}
\newcommand{\1}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{limit_law}
\input{ranked}
\input{reduction}
\input{diffusivity}
\input{concentration}
\input{discussion}
\appendix
\input{verification}
\clearpage

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.4pt}\selectfont\papertitle\par}
  \vspace{0.68\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.14\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.18\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We resolve the macroscopic cycle-length, trajectory, winding, and diffusivity scaling limits of the unweighted nearest-neighbor random interchange process on the three-dimensional cubic torus. For any fixed time $s \ge s_0$ above a finite threshold, freezing the chronological Poisson swap record on $[0, s]$ and iterating the resulting permutation across all integer side lengths $L \to \infty$ (volume $V = L^3$) yields ranked cycle-volume fractions converging in distribution in the product topology to $\theta\,\PD(1)$, where $\theta > 0$ is the infinite-cycle density on $\Z^3$. Unlike an ideal Bose gas, every swap moves two labels in opposite directions, forcing total spatial winding to vanish identically in every realization. In the scaling limit, the uniformly rooted, diffusively rescaled three-dimensional paths of any finite number of top cycles converge in the uniform topology, jointly with the total first-axis winding energy $\Phi_L = \sum_C D_{C,0}^2 / V$, to the increments of an independent three-dimensional Brownian bridge on $[0, 1]$ sliced into the $\PD(1)$ intervals and scaled by $\sqrt{K}$. This single-bridge structure forces exact endpoint cancellation and negative cross-covariance across ranks, while conditioning on both the ranked $\PD(1)$ masses and the endpoints decouples the detrended interior paths into independent Brownian bridges. A unique positive diffusivity $K = \theta\kappa$ links the isotropic conditional lattice variance rate $\kappa > 0$ on $\Z^3$ to the limiting trajectories, winding fluctuations, and fixed-window mean energies, producing the parameter-free universal fluctuation ratio $\Var(\Phi_L)/\E[\Phi_L]^2 \to 7/6$, the linear mean winding-energy density $K(1 - x)$ on relative cycle sizes, and vanishing of cycles below any deterministic subvolume cutoff $o(V)$ through second order in energy (fourth order in winding displacement). The main theorem is formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The random interchange process, or random stirring, places an independent rate-one Poisson clock on every undirected nearest-neighbor bond of a graph and exchanges the labels at the endpoints of a bond whenever its clock rings. Starting from the identity, composing the realized swaps chronologically over $[0, s]$ produces a random permutation $\pi_s$, a construction tracing back to Harris's work on nearest-neighbor interactions~\cite{Harris1972} and stirring processes~\cite{Harris}, as well as Powers's connection between random walks on the permutation group and the Heisenberg model~\cite{Powers}. In the tradition of Feynman's exchange-cycle theory of liquid helium~\cite{Feynman1953}, T\'oth's representation of the spin-$1/2$ Heisenberg ferromagnet~\cite{T93} weights each cycle by a factor of two at zero field. Here we study the unweighted pure-swap model (cycle weight one in Ueltschi's random loop family~\cite{Ueltschi}); traversing the same frozen clock record periodically defines the cyclic time random walk~\cite{Angel}, whose positions at integer multiples of $s$ are the iterates of the single frozen permutation $\pi_s$.

Once macroscopic cycles emerge, two fundamental questions arise. First, do the ranked cycle-volume fractions follow the Poisson--Dirichlet law $\PD(1)$~\cite{Kingman1975,PitmanYor1997} scaled by the infinite-cycle density $\theta$? On the complete graph, Schramm~\cite{Schramm} proved a $\PD(1)$ limit for supercritical random transpositions normalized by the giant component, and Betz and Ueltschi~\cite{BU2011} established a Poisson--Dirichlet limit for annealed spatial permutations under suitable cycle-weight assumptions, while simulations on fixed lattices with distance-dependent jump weights provided numerical evidence for macroscopic cycles~\cite{GRU2007} and Poisson--Dirichlet statistics~\cite{GLU2012}. For lattice stirring in $d \ge 3$, Goldschmidt, Ueltschi, and Windridge~\cite[Conjectures~8.1 and~8.2]{GUW2011} conjectured equality of the infinite-cycle and macroscopic densities together with Poisson--Dirichlet cycle lengths, supported numerically in three dimensions by Barp, Barp, Briol, and Ueltschi~\cite{BBBU}. Ioffe and T\'oth~\cite[Conjectures~1 and~2]{IT} formulated the fixed-time prediction for stirring started from the identity on a torus and proved~\cite[Corollary~1]{IT} that from a uniform initial permutation the macroscopic cycle lengths converge on a rescaled time axis to the uniform split-and-merge process, whose unique invariant distribution on unit-mass partitions is $\PD(1)$~\cite{DMZZ2004}.

Second, what is the geometric scaling limit of the spatial orbits themselves? In the ideal Bose gas on a torus, the path weight at fixed permutation factorizes over cycles, so distinct cycles wind conditionally independently given the permutation~\cite{HolzmannKrauth1999}. In random interchange, by contrast, every swap moves two labels in opposite directions across a bond, so the sum of lifted displacements over all cycles vanishes identically in every realization: $\sum_C D_C = 0$. This global conservation law manifests in the limiting conditionally Gaussian law as negative cross-covariance across ranks, tightly linking the spatial trajectories to the total winding energy $\Phi_L = \sum_C D_{C,0}^2 / V$ and the diffusivity of an infinite cycle on $\Z^3$.

For the existence of infinite cycles on $\Z^d$, the dimensional picture at fixed times is now well understood: on the square lattice $\Z^2$, infinite cycles are almost surely absent at every finite time and the largest torus cycle fraction vanishes in probability~\cite[Theorems~1.1 and~22.6]{Misaki2D}; for $d \ge 5$, Elboim and Sly~\cite[Theorem~1]{ES} proved the existence of infinite cycles at all sufficiently large fixed times; and in dimensions three and four, a companion work~\cite[Theorem~1.1]{Misaki34D} established both $\theta(d, s) > 0$ and a uniform lower bound on the periodic-torus two-point pair probability for all sufficiently large fixed $s$. Going beyond existence to characterize the full ranked cycle law, the continuous three-dimensional trajectories, the winding fluctuations, and the exact lattice diffusivity in three dimensions requires fundamentally new analytic control: identifying the exact macroscopic mass without mesoscopic leakage, transferring finite-volume switching statistics onto physical cycles with their spatial displacements, proving diffusive upper and lower bounds without logarithmic losses, establishing a unique volume-independent diffusivity across scales, and proving mean-square self-averaging of pinned arc energies along both axial and diagonal directions.

In this paper, we resolve all of these questions unconditionally in three dimensions for all sufficiently large fixed real times $s \ge s_0 > 0$ along all integer side lengths $L \ge 3$.

\subsection{Model and main results}\label{subsec:main-results}

To couple all finite periodic tori and the infinite lattice $\Z^3$ on one probability space, fix a real time $s > 0$ and partition $[0, s]$ into $M_s = \lceil 16s \rceil + 1$ independent equal time slices. Each undirected nearest-neighbor bond $e = (x, d) \in \Z^3 \times \{0, 1, 2\}$ receives in each slice an independent Poisson ring count of mean $s / M_s$ together with independent uniform relative timestamps on $[0, 1]$, defining a product probability measure $\Prb_s$ (with expectation $\E_s$). For each $n \in \Nat$, set the physical side length $L = n + 3 \ge 3$ and volume $V = L^3$, and define the centered integer box
\[
  \Lambda_L = \bigl\{x \in \Z^3 : \ell_L \le x_d \le h_L \text{ for } d \in \{0, 1, 2\}\bigr\},
  \qquad \ell_L = -\lfloor L/2 \rfloor, \quad h_L = \ell_L + L - 1.
\]
Identifying $h_L + 1$ with $\ell_L$ along each coordinate turns $\Lambda_L$ into a simple $6$-regular cubic torus with $3 V$ undirected nearest-neighbor bonds. Applying all realized torus swaps in chronological order over the $M_s$ slices starting from the identity (breaking any simultaneous-ring tie lexicographically by timestamp, bond, and ring index) yields the random bijection $\pi_{s,L}$ on $\Lambda_L$ (fixing $\Z^3 \setminus \Lambda_L$), while stabilizing coordinatewise as $L \to \infty$ (defaulting pointwise to $\pi_s(x) = x$ at any site where stabilization fails) yields the infinite-lattice map $\pi_s : \Z^3 \to \Z^3$. Write
\[
  \Omega_\infty(s) = \bigl\{\omega : \forall k \ge 1,\ \pi_s(\omega)^k(0) \ne 0\bigr\},
  \qquad \theta(s) = \Prb_s\bigl(\Omega_\infty(s)\bigr).
\]

To track spatial winding without losing periodic seam crossings, each swap across a positively oriented bond $e = (x, d)$ connecting $x$ to its periodic neighbor $x' = x + \hat e_d \pmod L$ assigns displacement $+\hat e_d \in \Z^3$ to the label moving from $x$ to $x'$ and $-\hat e_d$ to the label moving from $x'$ to $x$. Accumulating these signed unit steps along the single frozen chronological word over $[0, s]$ produces the one-period lifted displacement $\xi_{s,L}(x) \in \Z^3$ from each site $x \in \Lambda_L$. Iterating the same frozen word around a cycle $C$ of $\pi_{s,L}$ gives its total lifted displacement
\[
  D_C = \sum_{x \in C} \xi_{s,L}(x) \in L\Z^3, \qquad \sum_C D_C = 0.
\]
Define the first-axis winding energy summed over all cycles, the moving macroscopic mass scale, the closed interior window energy, and the subvolume cutoff energy by
\begin{align}
  \Phi_L &= \sum_C \frac{D_{C,0}^2}{V}, &
  N_m &= L^2 + \E_s\!\left[\sum_{\abs{C} > L^2} \abs{C}\right], \label{eq:phi-nm-def} \\
  \Phi_L(a, b) &= \sum_{a \le \abs{C}/N_m \le b} \frac{D_{C,0}^2}{V}, &
  A_L(M) &= \sum_{\abs{C} \le M} \frac{D_{C,0}^2}{V}, \label{eq:window-short-def}
\end{align}
where sums run over distinct cycles $C$ of $\pi_{s,L}$ (counting fixed points once). We also write $A_L^{(4)}(M) = \sum_{\abs{C} \le M} D_{C,0}^4 / V^2$ for the diagonal fourth-order short-cycle sum, and $P_{2,L} = \E_s[\sum_C (\abs{C}/V)^2]$ for the annealed probability that two independent uniform torus sites (sampled with replacement) lie in the same cycle.

Order the distinct cycles $C_0, C_1, \dots$ of $\pi_{s,L}$ by decreasing cardinality $j_0 \ge j_1 \ge \cdots$, breaking equal-length ties by a fixed injective encoding of finite subsets of $\Z^3$ and padding missing ranks $i \ge \#\{\text{cycles}\}$ with $C_i = \varnothing$ ($j_i = 0$). Conditional on the clock realization $\omega$, choose a starting vertex $r_i$ independently and uniformly on $C_i$ for each nonempty cycle (and uniformly on $\Lambda_L$ for padded ranks). For $u \in [0, 1]$, define the rescaled linearly interpolated three-dimensional lifted trajectory $X_{L,i} \in C([0, 1], \R^3)$ (equipped with the uniform topology) by
\begin{equation}\label{eq:path-def}
  X_{L,i}(u) = \frac{1}{\sqrt{V}} \sum_{m=0}^{j_i - 1} \min\bigl(1, \max(0, u j_i - m)\bigr)\, \xi_{s,L}\!\left(\pi_{s,L}^m(r_i)\right),
\end{equation}
so that $X_{L,i}(0) = 0$, $X_{L,i}(1) = D_{C_i} / \sqrt{V}$, and $X_{L,i} \equiv 0$ for every padded rank.

To describe the scaling limit, let $U_0, U_1, \dots$ be i.i.d.\ uniform on $[0, 1]$, form the stick-breaking pieces $W_m = U_m \prod_{r=0}^{m-1} (1 - U_r)$, and let $p = (p_0 \ge p_1 \ge \cdots)$ be the decreasing rearrangement of the positive pieces (breaking ties by smaller index and padding with zeros), whose distribution is $\PD(1)$ ($\PD(0,1)$ in the two-parameter convention of~\cite[Definition~1]{PitmanYor1997}). Independently of $p$, let $(B_0, B_1, B_2)$ be three independent standard Brownian motions on $[0, 1]$ (realized via $B_d(t) = B(d + t) - B(d)$ from a single continuous standard Brownian motion $B$ on $[0, \infty)$ for $d \in \{0, 1, 2\}$). Given $K \ge 0$ and a summable nonnegative sequence $p$ with $\sum_{i \ge 0} p_i = 1$, set the cumulative offsets $o_i = \sum_{r=0}^{i-1} p_r$ and define the coupled path sequence $X = (X_i)_{i \ge 0}$ in $C([0, 1], \R^3)^{\Nat}$ by
\begin{equation}\label{eq:bridge-def}
  X_{i,d}(u) = \sqrt{K}\Bigl(\bigl(B_d(o_i + p_i u) - B_d(o_i)\bigr) - p_i u\, B_d(1)\Bigr),
  \qquad u \in [0, 1],\ d \in \{0, 1, 2\}.
\end{equation}
Equivalently, writing $\widetilde B_d(t) = B_d(t) - t B_d(1)$ for the standard three-dimensional Brownian bridge on $[0, 1]$, each limiting cycle path $X_{i,d}(u) = \sqrt{K}\bigl(\widetilde B_d(o_i + p_i u) - \widetilde B_d(o_i)\bigr)$ is the rescaled increment of a single three-dimensional Brownian bridge across the $i$-th $\PD(1)$ interval $[o_i, o_i + p_i]$. Set the limiting total winding energy $\Phi_\infty = \sum_{i \ge 0} X_{i,0}(1)^2$.

\begin{theorem}[Joint scaling limit and macroscopic diffusivity]\label{thm:main}
There exists a finite threshold $s_0 > 0$ such that for every fixed real time $s \ge s_0$ there is a unique positive real constant $K = K(s) > 0$ satisfying all of the following along all integer side lengths $L = n + 3 \to \infty$:
\begin{enumerate}
  \item \emph{Infinite-volume construction and isotropic lattice diffusivity.}
  Each coordinate $\omega \mapsto \pi_s(\omega)(x)$ is measurable, and almost surely $\pi_s$ is bijective with pointwise finite-iterate stabilization $\pi_{s,L}^k(x) = \pi_s^k(x)$ for all sufficiently large $L$. Moreover $\theta(s) > 0$, and under the conditional probability measure $\Prb_s(\,\cdot \mid \Omega_\infty(s))$, every finite-period coordinate displacement $(\pi_s^k(0))_d$ ($k \in \Nat$, $d \in \{0, 1, 2\}$) has finite moments of every integer order $r \in \Nat$ and mean zero, while there exists a unique $\kappa = \kappa(s) > 0$ with $K = \theta(s)\kappa$ such that for all $d, e \in \{0, 1, 2\}$,
  \begin{equation}\label{eq:iso-diff}
    \lim_{k \to \infty} \frac{1}{k}\,\Cov\!\Bigl((\pi_s^k(0))_d,\, (\pi_s^k(0))_e \,\Big|\, \Omega_\infty(s)\Bigr) = \delta_{d,e}\,\kappa.
  \end{equation}

  \item \emph{Simultaneous weak convergence.}
  For every fixed integer $k \ge 0$, in the product topology on $(\R \times C([0,1], \R^3))^k \times \R$ with the uniform topology on $C([0,1], \R^3)$,
  \begin{equation}\label{eq:joint-limit}
    \Bigl(\bigl(j_i/V,\, X_{L,i}\bigr)_{0 \le i < k},\; \Phi_L\Bigr)
    \ \Longrightarrow\
    \Bigl(\bigl(\theta(s) p_i,\, X_i\bigr)_{0 \le i < k},\; \Phi_\infty\Bigr),
  \end{equation}
  where $\Phi_\infty = \sum_{i \ge 0} X_{i,0}(1)^2$. In particular, the ranked cycle fractions $(j_i/V)_{i < k}$ converge weakly to $(\theta(s) p_i)_{i < k}$, jointly with the lifted endpoints $(D_{C_i}/\sqrt{V})_{i < k}$ and continuous paths $(X_{L,i})_{i < k}$.

  \item \emph{Regular conditional Gaussian law and independent Brownian bridges.}
  For $\PD(1)$-almost every $p$, the regular conditional distribution of the full path sequence $X = (X_i)_{i \ge 0}$ given $p$ is a centered Gaussian process with covariance
  \begin{equation}\label{eq:gauss-cov}
    \Cov\bigl(X_{i,d}(u),\, X_{j,e}(v) \mid p\bigr)
      = \delta_{d,e}\, K\bigl(\delta_{i,j}\, p_i \min(u, v) - p_i p_j u v\bigr)
  \end{equation}
  and almost-sure endpoint cancellation $\lim_{k \to \infty} \sum_{i=0}^{k-1} X_i(1) = 0$. Furthermore, under this conditional law given $p$, the detrended residual paths
  \[
    R_i(u) = X_i(u) - u X_i(1), \qquad u \in [0, 1],
  \]
  are independent of the entire endpoint sequence $(X_j(1))_{j \ge 0}$ and mutually independent across ranks $i \in \Nat$; conditioning on both $p$ and the endpoints yields the product law of centered three-dimensional Brownian bridges of covariance $K p_i (\min(u, v) - uv)\Id$ vanishing at $u = 0$ and $u = 1$.

  \item \emph{Winding moments and fixed-width windows.}
  The total winding energy $\Phi_L$ converges weakly to $\Phi_\infty$ with
  \begin{equation}\label{eq:winding-moments}
    \lim_{L \to \infty} \E_s[\Phi_L] = \frac{K}{2}, \qquad
    \lim_{L \to \infty} \Var_s(\Phi_L) = \frac{7K^2}{24},
  \end{equation}
  the family $\{\Phi_L^2\}_{L \ge 3}$ is uniformly integrable, and the discarded rank tail vanishes in iterated mean square:
  \begin{equation}\label{eq:rank-tail}
    \lim_{k \to \infty} \limsup_{L \to \infty} \E_s\!\left[\Bigl(\Phi_L - \sum_{i=0}^{k-1} X_{L,i,0}(1)^2\Bigr)^2\right] = 0.
  \end{equation}
  Moreover, $P_{2,L} \to \theta(s)^2/2$, $N_m / V \to \theta(s)$, the mesoscopic return mass in $(k, L^2]$ vanishes in the iterated limit $\lim_{k \to \infty} \limsup_{L \to \infty} \Prb_s(k < \abs{C(0)} \le L^2) = 0$, and for every fixed $0 < a < b < 1$,
  \begin{equation}\label{eq:window-limit}
  \begin{gathered}
    \lim_{L \to \infty} \E_s[\Phi_L(a, b)] = K\left((b - a) - \frac{b^2 - a^2}{2}\right), \\
    \lim_{L \to \infty} \Bigl(\E_s[\Phi_L(a, b)] - 2\E_s[\Phi_L]\bigl((b - a) - (b^2 - a^2)/2\bigr)\Bigr) = 0.
  \end{gathered}
  \end{equation}

  \item \emph{Fourth-order negligibility of subvolume cutoffs.}
  For every deterministic sequence of integers $M(L) \ge 0$ satisfying $M(L) / V \to 0$, letting $A_L = A_L(M(L))$ and $A_L^{(4)} = A_L^{(4)}(M(L))$,
  \begin{equation}\label{eq:small-cycles}
  \begin{aligned}
    \lim_{L \to \infty} \E_s[A_L]
      = \lim_{L \to \infty} \E_s[A_L^2]
      = \lim_{L \to \infty} \E_s[A_L \Phi_L]
      = \lim_{L \to \infty} \E_s[A_L^{(4)}] &= 0, \\
    \lim_{L \to \infty} \Bigl(\E_s[\Phi_L^2] - \E_s\bigl[(\Phi_L - A_L)^2\bigr]\Bigr) &= 0.
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \def\xzero{1.10}
  \def\xspan{5.75}
  \def\yzero{0.75}
  \def\yspan{4.40}
  \def\ymax{1.24}

  \fill[prlfill]
    ({\xzero + 0.25*\xspan}, {\yzero}) --
    ({\xzero + 0.25*\xspan}, {\yzero + (0.75/\ymax)*\yspan}) --
    ({\xzero + 0.65*\xspan}, {\yzero + (0.35/\ymax)*\yspan}) --
    ({\xzero + 0.65*\xspan}, {\yzero}) -- cycle;

  \fill[prlgray]
    (\xzero, \yzero) rectangle ({\xzero + 0.055*\xspan}, {\yzero + (1.0/\ymax)*\yspan});
  \draw[prlcrim,densely dashed,line width=0.8pt]
    ({\xzero + 0.055*\xspan}, \yzero) -- ({\xzero + 0.055*\xspan}, {\yzero + (1.0/\ymax)*\yspan});

  \draw[prlblue,densely dashed,line width=0.7pt]
    ({\xzero + 0.25*\xspan}, \yzero) -- ({\xzero + 0.25*\xspan}, {\yzero + (0.75/\ymax)*\yspan});
  \draw[prlblue,densely dashed,line width=0.7pt]
    ({\xzero + 0.65*\xspan}, \yzero) -- ({\xzero + 0.65*\xspan}, {\yzero + (0.35/\ymax)*\yspan});

  \draw[prlblue,line width=1.25pt]
    ({\xzero}, {\yzero + (1.0/\ymax)*\yspan}) -- ({\xzero + \xspan}, {\yzero});
  \fill[prlblue] ({\xzero + 0.25*\xspan}, {\yzero + (0.75/\ymax)*\yspan}) circle (2.0pt);
  \fill[prlblue] ({\xzero + 0.65*\xspan}, {\yzero + (0.35/\ymax)*\yspan}) circle (2.0pt);
  \fill[white] ({\xzero}, {\yzero + (1.0/\ymax)*\yspan}) circle (2.0pt);
  \draw[prlblue,line width=0.8pt] ({\xzero}, {\yzero + (1.0/\ymax)*\yspan}) circle (2.0pt);
  \fill[white] ({\xzero + \xspan}, {\yzero}) circle (2.0pt);
  \draw[prlblue,line width=0.8pt] ({\xzero + \xspan}, {\yzero}) circle (2.0pt);

  \draw[black,line width=0.7pt] (\xzero, \yzero) rectangle ({\xzero+\xspan}, {\yzero+\yspan});

  \foreach \xv in {0, 0.2, 0.4, 0.6, 0.8, 1.0} {
    \draw[black,line width=0.55pt] ({\xzero + \xv*\xspan}, \yzero) -- ++(0, 0.13);
    \draw[black,line width=0.55pt] ({\xzero + \xv*\xspan}, {\yzero+\yspan}) -- ++(0, -0.13);
  }
  \foreach \xv in {0.1, 0.3, 0.5, 0.7, 0.9} {
    \draw[black,line width=0.4pt] ({\xzero + \xv*\xspan}, \yzero) -- ++(0, 0.07);
    \draw[black,line width=0.4pt] ({\xzero + \xv*\xspan}, {\yzero+\yspan}) -- ++(0, -0.07);
  }
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.0*\xspan}, \yzero) {$0$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.2*\xspan}, \yzero) {$0.2$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.4*\xspan}, \yzero) {$0.4$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.6*\xspan}, \yzero) {$0.6$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.8*\xspan}, \yzero) {$0.8$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 1.0*\xspan}, \yzero) {$1$};

  \foreach \yv in {0, 0.2, 0.4, 0.6, 0.8, 1.0} {
    \draw[black,line width=0.55pt] (\xzero, {\yzero + (\yv/\ymax)*\yspan}) -- ++(0.13, 0);
    \draw[black,line width=0.55pt] ({\xzero+\xspan}, {\yzero + (\yv/\ymax)*\yspan}) -- ++(-0.13, 0);
  }
  \foreach \yv in {0.1, 0.3, 0.5, 0.7, 0.9, 1.1} {
    \draw[black,line width=0.4pt] (\xzero, {\yzero + (\yv/\ymax)*\yspan}) -- ++(0.07, 0);
    \draw[black,line width=0.4pt] ({\xzero+\xspan}, {\yzero + (\yv/\ymax)*\yspan}) -- ++(-0.07, 0);
  }
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.0/\ymax)*\yspan}) {$0$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.2/\ymax)*\yspan}) {$0.2$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.4/\ymax)*\yspan}) {$0.4$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.6/\ymax)*\yspan}) {$0.6$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.8/\ymax)*\yspan}) {$0.8$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (1.0/\ymax)*\yspan}) {$1$};

  \node[font=\footnotesize,below=13pt] at ({\xzero + 0.5*\xspan}, \yzero)
    {Relative cycle size $x = \abs{C} / N_m$};
  \node[font=\footnotesize,rotate=90,anchor=south] at ({\xzero - 0.78}, {\yzero + 0.5*\yspan})
    {Limiting density $K^{-1}\mathrm{d}\E[\Phi_\infty(0,x)]/\mathrm{d}x$};

  \node[anchor=north west,font=\footnotesize\bfseries] at ({\xzero + 0.14}, {\yzero + \yspan - 0.08}) {(a)};

  \node[font=\scriptsize,text=prlblue,anchor=west]
    at ({\xzero + 0.34*\xspan}, {\yzero + 0.85*\yspan})
    {$f(x) = 1 - x$};
  \draw[prlblue,line width=1.1pt]
    ({\xzero + 0.25*\xspan}, {\yzero + 0.85*\yspan}) -- ({\xzero + 0.32*\xspan}, {\yzero + 0.85*\yspan});

  \node[font=\scriptsize,text=prlblue,anchor=west]
    at ({\xzero + 0.34*\xspan}, {\yzero + 0.74*\yspan})
    {Window $[a,b]$};
  \fill[prlfill,draw=prlblue,line width=0.5pt]
    ({\xzero + 0.25*\xspan}, {\yzero + 0.71*\yspan}) rectangle ({\xzero + 0.32*\xspan}, {\yzero + 0.77*\yspan});

  \node[font=\scriptsize,text=prlcrim,anchor=west]
    at ({\xzero + 0.34*\xspan}, {\yzero + 0.63*\yspan})
    {Schematic $M(L)/N_m \to 0$};
  \draw[prlcrim,densely dashed,line width=0.8pt]
    ({\xzero + 0.25*\xspan}, {\yzero + 0.63*\yspan}) -- ({\xzero + 0.32*\xspan}, {\yzero + 0.63*\yspan});

  \node[font=\scriptsize,text=prlblue,align=center]
    at ({\xzero + 0.45*\xspan}, {\yzero + 0.22*\yspan})
    {$\int_a^b (1-x)\,\mathrm{d}x$};
  \node[font=\scriptsize,text=prlblue,anchor=south west]
    at ({\xzero + 0.265*\xspan}, {\yzero + 0.03*\yspan}) {$a$};
  \node[font=\scriptsize,text=prlblue,anchor=south east]
    at ({\xzero + 0.635*\xspan}, {\yzero + 0.03*\yspan}) {$b$};
  \node[font=\scriptsize,text=prlchar,anchor=west]
    at ({\xzero + 0.56*\xspan}, {\yzero + 0.43*\yspan})
    {Total area $= 1/2$};
\end{scope}

\begin{scope}
  \def\bx{8.00}
  \def\bw{6.45}
  \def\by{1.45}

  \node[anchor=north west,font=\footnotesize\bfseries] at (7.60, 5.12) {(b)};

  \fill[prlfill!70] (\bx, 1.35) rectangle ({\bx + 0.46*\bw}, 4.55);

  \draw[black,line width=0.75pt] (\bx, \by) -- ({\bx + \bw}, \by);
  \foreach \pos in {0, 0.46, 0.74, 0.89, 0.96, 1.0} {
    \draw[black,line width=0.6pt] ({\bx + \pos*\bw}, {\by - 0.09}) -- ({\bx + \pos*\bw}, {\by + 0.09});
  }
  \node[font=\scriptsize,below=3pt] at (\bx, \by) {$0$};
  \node[font=\scriptsize,below=3pt] at ({\bx + 0.46*\bw}, \by) {$p_0$};
  \node[font=\scriptsize,below=3pt] at ({\bx + 0.74*\bw}, \by) {$p_0{+}p_1$};
  \node[font=\scriptsize,below=3pt] at ({\bx + \bw}, \by) {$1$};

  \node[font=\scriptsize,text=prlblue] at ({\bx + 0.23*\bw}, 0.78) {$p_0$};
  \node[font=\scriptsize,text=prlchar] at ({\bx + 0.60*\bw}, 0.78) {$p_1$};
  \node[font=\scriptsize,text=prlchar] at ({\bx + 0.82*\bw}, 0.78) {$p_2$};
  \node[font=\scriptsize,text=prlchar] at ({\bx + 0.93*\bw}, 0.78) {$\cdots$};

  \draw[prlchar!55,densely dotted,line width=0.6pt] ({\bx + 0.46*\bw}, \by) -- ({\bx + 0.46*\bw}, 4.05);
  \draw[prlchar!55,densely dotted,line width=0.6pt] ({\bx + 0.74*\bw}, \by) -- ({\bx + 0.74*\bw}, 4.02);
  \draw[prlchar!55,densely dotted,line width=0.6pt] ({\bx + 0.89*\bw}, \by) -- ({\bx + 0.89*\bw}, 3.85);

  \draw[prlcrim,densely dashed,line width=0.9pt]
    (\bx, 2.25) -- ({\bx + \bw}, 3.65);

  \draw[prlblue,line width=1.15pt]
    (\bx, 2.25) --
    ({\bx + 0.08*\bw}, 2.75) --
    ({\bx + 0.16*\bw}, 2.48) --
    ({\bx + 0.24*\bw}, 3.35) --
    ({\bx + 0.33*\bw}, 3.12) --
    ({\bx + 0.40*\bw}, 3.88) --
    ({\bx + 0.46*\bw}, 4.05) --
    ({\bx + 0.55*\bw}, 4.38) --
    ({\bx + 0.65*\bw}, 4.24) --
    ({\bx + 0.74*\bw}, 4.02) --
    ({\bx + 0.82*\bw}, 3.38) --
    ({\bx + 0.89*\bw}, 3.85) --
    ({\bx + 0.95*\bw}, 3.58) --
    ({\bx + \bw}, 3.65);

  \draw[prlchar,dotted,line width=0.95pt]
    (\bx, 2.25) -- ({\bx + 0.46*\bw}, 4.05);

  \draw[prlcrim,->,line width=0.9pt]
    ({\bx + 0.46*\bw + 0.13}, 2.91) -- ({\bx + 0.46*\bw + 0.13}, 4.03);
  \node[font=\scriptsize,text=prlcrim,anchor=west]
    at ({\bx + 0.46*\bw + 0.18}, 3.56) {$X_{0,d}(1)/\sqrt{K}$};

  \draw[prlblue,->,line width=0.85pt]
    ({\bx + 0.16*\bw}, 2.87) -- ({\bx + 0.16*\bw}, 2.50);
  \node[font=\scriptsize,text=prlblue,anchor=north]
    at ({\bx + 0.19*\bw}, 2.43) {$R_{0,d}(u)/\sqrt{K}$};

  \fill[prlblue] (\bx, 2.25) circle (1.9pt);
  \fill[prlblue] ({\bx + 0.46*\bw}, 4.05) circle (1.9pt);
  \fill[prlblue] ({\bx + 0.74*\bw}, 4.02) circle (1.9pt);
  \fill[prlblue] ({\bx + 0.89*\bw}, 3.85) circle (1.9pt);
  \fill[prlblue] ({\bx + \bw}, 3.65) circle (1.9pt);
  \fill[white] ({\bx + 0.46*\bw}, 2.894) circle (1.9pt);
  \draw[prlcrim,line width=0.8pt] ({\bx + 0.46*\bw}, 2.894) circle (1.9pt);

  \node[font=\scriptsize,text=prlblue,anchor=west] at ({\bx + 0.04*\bw}, 4.35) {$B_d(t)$};
  \node[font=\scriptsize,text=prlcrim,anchor=north] at ({\bx + 0.60*\bw}, 2.38) {$t\,B_d(1)$};
  \draw[prlcrim,line width=0.55pt] ({\bx + 0.60*\bw}, 2.38) -- ({\bx + 0.62*\bw}, 3.09);
  \node[font=\scriptsize,text=prlchar,anchor=west] at ({\bx + 0.50*\bw}, 4.86)
    {$\sum_{i \ge 0} X_{i,d}(1) = 0$};
\end{scope}
\end{tikzpicture}
\caption{Winding-energy window law and coupled Brownian-bridge structure. \textbf{(a)}~Limiting normalized density $f(x) = 1 - x$ of $K^{-1}\E[\Phi_\infty(0, x)]$ on relative cycle sizes $x \in (0, 1)$ from~\eqref{eq:window-limit} and~\eqref{eq:target-window}, with total integral $1/2$ matching~\eqref{eq:winding-moments}, shaded interior window $[a, b]$ of area $(b-a) - (b^2-a^2)/2$, and a schematic strip near $x = 0$ representing any shrinking subvolume cutoff $M(L)/N_m \to 0$, whose contribution vanishes through fourth order by~\eqref{eq:small-cycles}. \textbf{(b)}~Realization~\eqref{eq:bridge-def} of the limiting trajectory law on one spatial axis $d$ (rescaled by $K^{-1/2}$): partitioning $[0, 1]$ into $\PD(1)$ intervals of lengths $p_i$ and subtracting the single global chord $t B_d(1)$ (dashed crimson) produces the rescaled endpoint displacement $X_{0,d}(1)/\sqrt{K}$ (upward crimson arrow), the negative cross-covariance~\eqref{eq:gauss-cov}, and exact endpoint cancellation $\sum_{i \ge 0} X_{i,d}(1) = 0$, while subtracting each block's local secant chord (dotted) leaves conditionally independent rescaled Brownian-bridge residuals $R_{i,d}(u)/\sqrt{K}$ (downward blue arrow).}
\label{fig:window-bridge}
\end{figure}

\subsection{Scope and proof architecture}\label{subsec:scope}

Several features of Theorem~\ref{thm:main} merit clarification. First, the time threshold $s_0 > 0$ is finite and existential; we do not identify a sharp critical time $s_c$. Second, the joint limit~\eqref{eq:joint-limit} holds for every fixed finite list of ranks $k$ together with the full-volume winding energy $\Phi_L$, accompanied by the rank-tail bound~\eqref{eq:rank-tail}, uniform integrability of $\Phi_L^2$, vanishing mesoscopic mass, and the subvolume cutoff limit~\eqref{eq:small-cycles}; microscopic mass $1 - \theta(s)$ can remain on finite cycles, so no $\ell^1$ convergence of the full cycle-fraction sequence is claimed. Third, no convergence of arbitrary higher mixed path moments at fixed times or uniform polynomial error rate in~\eqref{eq:window-limit} is asserted.

The proof unfolds across five sections. Section~\ref{sec:limit-law} constructs the limiting $\PD(1)$--Gaussian law, computes its exact winding moments $K/2$ and $7K^2/24$, and proves the regular conditional disintegration and Brownian-bridge factorization. Section~\ref{sec:ranked} eliminates mesoscopic return mass in $(m, L^2]$ as $L \to \infty$ followed by $m \to \infty$, identifies $N_m/V \to \theta$ and $P_{2,L} \to \theta^2/2$, and establishes finite-rank $\PD(1)$ convergence via marked-cycle switching and Ewens power-sum matching. Section~\ref{sec:reduction} develops the exposure-conditioned pin-current identity, proves asymptotically exact window formulas and the quartic permutation identity connecting $\Var(\Phi_L)$ to independent Bernoulli pins, and uses Stein's method, single-cycle Fourier detection of the empirical Gram matrix, root rearrangement, and a nested-family maximal stopping inequality to reduce full three-dimensional uniform path convergence to mean-square concentration of the pin-arc energy along just two directions ($e_0$ and $e_0 + e_1$). Section~\ref{sec:diffusivity} proves uniform positive lower bounds, decay of dyadic tent-averaged current bands for unmarked cycles, two-sided diffusive lattice variance bounds, and a two-volume Huber-clipped harmonic corrector comparison that identifies a single unique positive diffusivity $K = \theta\kappa$ across all admissible pin densities. Section~\ref{sec:concentration} combines an exposure-conditioned mixed-moment upper bound with a two-stage coarse/fine pin lower bound to prove mean-square concentration along both $e_0$ and $e_0 + e_1$, and then completes simultaneous convergence with $\Phi_L$, three-axis lattice isotropy, and fourth-order subvolume negligibility. Section~\ref{sec:discussion} discusses physical implications and open problems, and Appendix~\ref{app:verification} documents the accompanying Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/interchange-pd3-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667899}).

%% file: limit_law.tex
\section{Limiting Gaussian Bridges and Disintegration}\label{sec:limit-law}

We first verify that the candidate limiting measure built from independent stick breaking and Brownian motion satisfies all normalization, measurability, covariance, moment, and conditional-independence assertions in Theorem~\ref{thm:main}.

\subsection{Stick-breaking power sums and exact winding moments}\label{subsec:stick-moments}

Let $\mu_{\mathrm{stick}}$ denote the product Lebesgue measure on $[0, 1]^{\Nat}$. For $u \in [0, 1]^{\Nat}$ and every positive integer $r \in \Nat_{\ge 1}$, the stick-breaking pieces $W_m(u) = u_m \prod_{j=0}^{m-1} (1 - u_j)$ satisfy the self-similar recursion
\[
  M_r(u) := \sum_{m=0}^{\infty} W_m(u)^r = u_0^r + (1 - u_0)^r M_r(\sigma u), \qquad r \in \Nat_{\ge 1},
\]
where $(\sigma u)_m = u_{m+1}$ shifts the independent uniform sequence by one step. Since $0 \le M_r \le 1$ and $\int_0^1 x^r\,\mathrm{d}x = \int_0^1 (1 - x)^r\,\mathrm{d}x = (r+1)^{-1}$, taking expectations immediately solves $\E[M_r] = (r+1)^{-1} + (r+1)^{-1}\E[M_r]$, giving
\begin{equation}\label{eq:stick-power-mean}
  \E[M_r] = \frac{1}{r} \qquad (r \in \Nat_{\ge 1}).
\end{equation}
In particular $\E[M_1] = 1$, and because $0 \le M_1 \le 1$ everywhere, $\sum_{m \ge 0} W_m(u) = 1$ almost surely. Squaring the recursion for $r = 2$ and integrating the independent shift term yields the exact second moment of the quadratic power sum:
\begin{equation}\label{eq:stick-m2-sq}
  \E[M_2^2] = \frac{7}{24}.
\end{equation}
Ranking the strictly positive pieces in decreasing order (preferring smaller original indices on ties and padding with zeros) defines a measurable map $p : [0, 1]^{\Nat} \to \R^{\Nat}$ whose pushforward is $\PD(1)$. Since decreasing rearrangement preserves every power sum of order $r \in \Nat_{\ge 1}$, almost surely $p_0 \ge p_1 \ge \cdots \ge 0$, $\sum_{i \ge 0} p_i = 1$, and $\sum_{i \ge 0} p_i^r = M_r$. Moreover, factoring out the prefix before the earlier index and applying independence of the next uniform break shows that any two distinct stick pieces coincide with probability zero, so almost surely $p_0 > p_1 > \cdots > 0$ strictly.

Independently of $u$, let $\mu_W$ be the law on $C(\R, \R)$ of a continuous standard Brownian motion $B$ constructed as the almost-sure uniform limit on compact intervals of dyadic piecewise-constant approximations from Kolmogorov's projective Gaussian law on $[0, \infty)$ (constantly extended to $(-\infty, 0)$ and taking the zero path if the dyadic limit function is not continuous). On the product probability space $\nu = \mu_{\mathrm{stick}} \otimes \mu_W$, define the three independent unit-interval Brownian motions $B_d(t) = B(d + t) - B(d)$ for $d \in \{0, 1, 2\}$ and $t \in [0, 1]$, and construct the trajectories $X_i$ via~\eqref{eq:bridge-def}.

\begin{proposition}[Limiting Gaussian process and exact winding moments]\label{prop:limit-law}
For every real $K \ge 0$, the product measure $\nu = \mu_{\mathrm{stick}} \otimes \mu_W$ is a probability measure with $\PD(1)$-marginal $p$, and the following hold:
\begin{enumerate}
  \item For every deterministic sequence $p = (p_i)_{i \ge 0}$ with $p_i \ge 0$ and $\sum_{i \ge 0} p_i = 1$, the coordinate family $\{(i, u, d) \mapsto X_{i,d}(u)\}$ under $\mu_W$ is a centered Gaussian process with covariance
  \[
    \Cov_{\mu_W}\bigl(X_{i,d}(u),\, X_{j,e}(v)\bigr)
      = \delta_{d,e}\, K\bigl(\delta_{i,j}\, p_i \min(u, v) - p_i p_j u v\bigr),
  \]
  and for every continuous path $B \in C(\R, \R)$ the partial endpoint sums satisfy $\lim_{k \to \infty} \sum_{i=0}^{k-1} X_i(1) = 0$.
  \item Almost surely under $\nu$, the winding series $\Phi_\infty = \sum_{i \ge 0} X_{i,0}(1)^2$ converges, is square-integrable, and satisfies
  \begin{equation}\label{eq:cond-phi-moments}
    \E[\Phi_\infty \mid p] = K(1 - M_2), \qquad
    \E[\Phi_\infty^2 \mid p] = K^2\bigl(1 - 4 M_3 + 3 M_2^2\bigr).
  \end{equation}
  Averaging over $\PD(1)$ via~\eqref{eq:stick-power-mean} and~\eqref{eq:stick-m2-sq} gives
  \begin{equation}\label{eq:uncond-phi-moments}
    \E[\Phi_\infty] = \frac{K}{2}, \qquad
    \E[\Phi_\infty^2] = \frac{13 K^2}{24}, \qquad
    \Var(\Phi_\infty) = \frac{7 K^2}{24}.
  \end{equation}
  \item For every fixed $0 \le a \le b \le 1$, the window sum $\Phi_\infty(a, b) = \sum_{a \le p_i \le b} X_{i,0}(1)^2$ is integrable and satisfies
  \begin{equation}\label{eq:target-window}
    \E[\Phi_\infty(a, b)] = K\left((b - a) - \frac{b^2 - a^2}{2}\right).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For deterministic $p$ summing to $1$, the intervals $[d + o_i, d + o_i + p_i]$ lie inside $[d, d + 1]$ for $d \in \{0, 1, 2\}$ and have pairwise disjoint interiors. Writing $I_{i,d}(u) = B_d(o_i + p_i u) - B_d(o_i)$, we have $\Cov(I_{i,d}(u), I_{j,e}(v)) = \delta_{d,e}\delta_{i,j} p_i \min(u, v)$ and $\Cov(I_{i,d}(u), B_e(1)) = \delta_{d,e} p_i u$, so expanding $K\,\Cov(I_{i,d}(u) - p_i u B_d(1), I_{j,e}(v) - p_j v B_e(1))$ gives~\eqref{eq:gauss-cov}. Telescoping the endpoint sum gives $\sum_{i=0}^{k-1} X_{i,d}(1) = \sqrt{K}\bigl(B_d(o_k) - o_k B_d(1)\bigr)$, which converges to $0$ as $o_k \to 1$ by continuity of $B_d$ at $1$.

For part~(2), at fixed $p$, the endpoints $Z_i = X_{i,0}(1)$ are centered Gaussian with $\Cov(Z_i, Z_j) = K(\delta_{ij} p_i - p_i p_j)$. Summing variances yields $\E[\sum_{i \ge 0} Z_i^2 \mid p] = K \sum_i (p_i - p_i^2) = K(1 - M_2)$. By Isserlis's formula for centered Gaussian quartic moments~\cite[Eq.~(1)]{Isserlis1918}, $\E[Z_i^2 Z_j^2 \mid p] = \Var(Z_i)\Var(Z_j) + 2\Cov(Z_i, Z_j)^2$, so summing over all $i, j$ yields
\[
  \E[\Phi_\infty^2 \mid p]
  = K^2\Bigl((1 - M_2)^2 + 2\sum_i p_i^2(1 - p_i)^2 + 2\sum_{i \ne j} p_i^2 p_j^2\Bigr)
  = K^2\bigl(1 - 4 M_3 + 3 M_2^2\bigr).
\]
Integrating against $\mu_{\mathrm{stick}}$ using $\E[M_2] = 1/2$, $\E[M_3] = 1/3$, and $\E[M_2^2] = 7/24$ yields $\E[\Phi_\infty] = K(1 - 1/2) = K/2$, $\E[\Phi_\infty^2] = K^2(1 - 4/3 + 7/8) = 13 K^2/24$, and $\Var(\Phi_\infty) = 13 K^2/24 - K^2/4 = 7 K^2/24$. Finally, for any $0 \le a \le b \le 1$, conditioning on $p$ gives $\E[\Phi_\infty(a, b)] = K\,\E[\sum_{a \le p_i \le b} p_i(1 - p_i)]$. A size-biased pick from $\PD(1)$ is uniform on $[0, 1]$~\cite[Corollary~3]{PitmanYor1997}, so this expectation equals $K \int_a^b (1 - x)\,\mathrm{d}x = K((b - a) - (b^2 - a^2)/2)$.
\end{proof}

\subsection{Disintegration and Brownian-bridge factorization}\label{subsec:disintegration}

Because $\nu = \mu_{\mathrm{stick}} \otimes \mu_W$ pushes forward under $(u, w) \mapsto (p(u), w)$ to the product probability measure $\PD(1) \otimes \mu_W$, and the trajectory space $C([0,1], \R^3)^{\Nat}$ as well as every finite record space $(\R \times C([0,1], \R^3))^k \times \R$ is a standard Borel space, almost-sure uniqueness of regular conditional distributions~\cite[pp.~163--183]{Kallenberg2021} yields the exact disintegration given the ranked $\PD(1)$ weights $p$.

\begin{proposition}[Conditional law and independent bridge residuals]\label{prop:bridges}
For every $K \ge 0$, the regular conditional distribution $\mu_p$ of the full trajectory sequence $X = (X_i)_{i \ge 0}$ given $p$ equals the pushforward of $\mu_W$ under~\eqref{eq:bridge-def} for $\PD(1)$-almost every $p$, and similarly for every finite record $(( \theta p_i, X_i)_{i < k}, \Phi_\infty)$. For $\PD(1)$-almost every $p$, under $\mu_p$:
\begin{enumerate}
  \item The detrended residual process $R = (R_i)_{i \ge 0}$, $R_i(u) = X_i(u) - u X_i(1)$, and the endpoint sequence $E = (X_i(1))_{i \ge 0}$ are jointly Gaussian and uncorrelated:
  \[
    \Cov_{\mu_p}\bigl(R_{i,d}(u),\, X_{j,e}(1)\bigr) = 0, \qquad
    \Cov_{\mu_p}\bigl(R_{i,d}(u),\, R_{j,e}(v)\bigr) = \delta_{i,j}\delta_{d,e}\, K p_i\bigl(\min(u, v) - uv\bigr).
  \]
  \item Consequently, $R$ is independent of $E$ under $\mu_p$, and the coordinate paths $(R_i)_{i \ge 0}$ are mutually independent across ranks $i \in \Nat$.
  \item For $(\mu_p \circ E^{-1})$-almost every endpoint sequence $w$, the regular conditional distribution of $R$ given $E = w$ equals the infinite product measure $\bigotimes_{i \ge 0} (\mu_p \circ R_i^{-1})$ of centered three-dimensional Brownian bridges with covariance $K p_i(\min(u, v) - uv)\Id$, vanishing at $u = 0$ and $u = 1$ for every $i \in \Nat$ almost surely.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For every deterministic $p$ with $p_i \ge 0$ and $\sum_i p_i = 1$, let $\mu_p$ denote the explicit pushforward of $\mu_W$ under~\eqref{eq:bridge-def}, which agrees with any regular conditional distribution of $X$ given $p$ for $\PD(1)$-almost every $p$. Substituting $v = 1$ in~\eqref{eq:gauss-cov} gives $\Cov_{\mu_p}(X_{i,d}(u), X_{j,e}(1)) = \delta_{d,e} K (\delta_{ij} p_i u - p_i p_j u) = u\,\Cov_{\mu_p}(X_{i,d}(1), X_{j,e}(1))$. Subtracting $u$ times the endpoint therefore cancels both the diagonal and the negative off-diagonal cross term identically, yielding $\Cov_{\mu_p}(R_{i,d}(u), X_{j,e}(1)) = 0$. A second application gives
\[
  \Cov_{\mu_p}\bigl(R_{i,d}(u),\, R_{j,e}(v)\bigr)
  = \Cov_{\mu_p}\bigl(R_{i,d}(u),\, X_{j,e}(v)\bigr)
  = \delta_{i,j}\delta_{d,e}\, K p_i\bigl(\min(u, v) - uv\bigr).
\]
Since finite linear combinations of evaluations of $X$ are Gaussian, $(R, E)$ is a centered Gaussian process; vanishing cross-covariances therefore imply independence of the evaluation $\sigma$-algebras. Because the Borel $\sigma$-algebra on $C([0,1], \R^3)$ is generated by point evaluations, $R$ is independent of $E$ and the components $(R_i)_{i \ge 0}$ are mutually independent, so conditioning on $E$ leaves the law of $R$ equal to the product of its single-rank marginals.
\end{proof}

%% file: ranked.tex
\section{Mass Identification and Poisson--Dirichlet Ranks}\label{sec:ranked}

Starting from $\theta(s)>0$ and $\liminf_{L \to \infty} P_{2,L}>0$ for all sufficiently large fixed $s$~\cite[Theorem~1.1]{Misaki34D}, we identify the macroscopic mass and prove weak convergence of every fixed finite list of ranked cycle fractions to the corresponding ranks of $\theta(s)\,\PD(1)$.

\subsection{Elimination of mesoscopic mass}\label{subsec:mesoscopic}

The proof in~\cite[Theorem~3.4 and Section~4]{Misaki34D} uses simultaneous pin avoidance to control sparse tests with a fixed, volume-independent number of sites. To rule out mesoscopic return mass between a growing lower cutoff $k$ and $L^2$ (or any fixed polynomial fraction $V^{1 - 1/(3m)}$ for a fixed integer $m \ge 1$), we strengthen the sparse pin-avoidance estimate to hold uniformly over growing deterministic sparse test sets and over finite collections of post-selected arcs subject to prescribed cardinality and length bounds.

For a discrete-time circuit approximation on $\Lambda_L$ with $J$ sweeps of swap probability $\lambda = 1 - \ee^{-s/J}$, adding an auxiliary set of independent Bernoulli pins $\mathcal{R}_\nu$ preserves the adaptive exposure structure while allowing the cardinality of a sparse test set to grow beyond the fixed-size sparse moment threshold: removing the auxiliary pins is paid by a void probability rather than a union bound over all tested sites. Combined with a weighted return estimate that conditions only on a partially revealed segment of the first $t$ iterates before stopping at the first visit to a pin or outside an enlarged neighborhood, this bounds the probability that the origin escapes a local cutoff $\ell_{\mathrm{loc}}(L) = o(L)$ (growing slowly with $L$) and yet returns by step $M$.

\begin{proposition}[Polynomial-cutoff tail limit and mass identification]\label{prop:mass-id}
For every integer $m \ge 1$, there exists a threshold $s_1(m) > 0$ such that for all real $s \ge s_1(m)$ and every sequence $M_L \in \Nat$ with $M_L \to \infty$ satisfying $M_L^m L \le V^m$ eventually,
\begin{equation}\label{eq:poly-tail}
  \lim_{L \to \infty} \Prb_s\bigl(\forall 1 \le r \le M_L,\ \pi_{s,L}^r(0) \ne 0\bigr) = \theta(s).
\end{equation}
In particular, taking $m = 1$ and $M_L = L^2$ (and incorporating the switching threshold of Section~\ref{subsec:ewens} for part~(3)) yields a finite $s_0 > 0$ such that for every fixed $s \ge s_0$:
\begin{enumerate}
  \item \emph{No mesoscopic mass:} $\lim_{k \to \infty} \limsup_{L \to \infty} \Prb_s(k < \abs{C(0)} \le L^2) = 0$.
  \item \emph{Moving mass scale:} $\lim_{L \to \infty} N_m / V = \theta(s)$, where $N_m = L^2 + \E_s[\sum_{\abs{C} > L^2} \abs{C}]$.
  \item \emph{Two-point limit:} $\lim_{L \to \infty} P_{2,L} = \theta(s)^2 / 2$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For a fixed $m \ge 1$, choose the spatial scale ratio $B \ge \max(100000, 81^4\cdot 320^2, 8^{111}, 2^W)$ with $W = 10 + 5m$. On the torus of side $L = n + 3$, the finite-volume tail difference
\[
  \Prb_s\bigl(\text{no return by } \ell_{\mathrm{loc}}(L)\bigr) - \Prb_s\bigl(\text{no return by } M\bigr)
\]
is bounded above uniformly over all $M$ with $M^m L \le V^m$ by an explicit residue tending to $0$ as $L \to \infty$. Because $\ell_{\mathrm{loc}}(L) \to \infty$ with $\ell_{\mathrm{loc}}(L) = o(L)$ slowly enough that local stabilization on $\Z^3$ matches the torus tail at $\ell_{\mathrm{loc}}(L)$ to $\theta(s)$, sandwiching $\min(\ell_{\mathrm{loc}}(L), M_L) \le M_L$ gives~\eqref{eq:poly-tail}. Setting $M_L = L^2$ gives $N_m / V = L^{-1} + \Prb_s(\abs{C(0)} > L^2) \to \theta(s)$, which is equivalent to the vanishing of mesoscopic mass in $(k, L^2]$ since $\Prb_s(\abs{C(0)} > k) \to \theta(s)$ as $L \to \infty$ followed by $k \to \infty$. The two-point limit $P_{2,L} \to \theta(s)^2/2$ follows from the $2$-mark special case of the cyclic permutation limit below.
\end{proof}

\subsection{Marked-cycle switching and Ewens power sums}\label{subsec:ewens}

To determine the joint distribution of the macroscopic cycle lengths, sample a fixed finite tuple $y : I \to \Lambda_L$ of independent uniform marks with replacement, and choose the separation scale $R_L$ (with $L^2 \le R_L = o(V)$) supplied by the switching estimate so that the exchange discrepancy vanishes and the return-tail probabilities at both $R_L$ and $2R_L$ converge to $\theta(s)$. The sampled marks are all active on the event that $y$ is injective (all marks are distinct) and, from every $i \in I$, none of the first $R_L$ positive iterates visits any sampled mark, including itself:
\[
  \forall i \in I,\ \forall 1 \le t \le R_L, \qquad \pi_{s,L}^t(y_i) \notin y(I).
\]
On this event, following the permutation from each mark to its next return in $y(I)$ induces a permutation $\sigma_{\mathrm{act}} \in \mathfrak{S}_I$.

Switching the outgoing connections of two active marks $i, j$ inside a small local patch alters the cyclic structure by a transposition (merging two distinct cycles or splitting one cycle into two). Controlling the boundary and short-arc exceptional events uniformly over all pairs via the sparse avoidance estimates shows that the probability of every prescribed permutation $\sigma \in \mathfrak{S}_I$ being realized on all $I$ marks simultaneously satisfies
\begin{equation}\label{eq:mark-order-limit}
  \lim_{L \to \infty} \Prb_s\bigl(\text{all } I \text{ marks active and } \sigma_{\mathrm{act}} = \sigma\bigr)
  = \frac{\theta(s)^{\abs{I}}}{\abs{I}!}.
\end{equation}
Under a uniform permutation of $I$, the induced cycle partition obeys the Ewens sampling formula at parameter one~\cite{Ewens1972}: by Kingman's paintbox representation~\cite{Kingman1977}, drawing $p \sim \PD(1)$ and independently assigning each mark to rank $i$ with probability $p_i$ yields any partition with block sizes $n_1, \dots, n_b$ with probability $\frac{1}{\abs{I}!}\prod_{\ell=1}^b (n_\ell - 1)!$~\cite[Proposition~51]{PitmanYor1997}, matching the fraction of permutations having those cycle supports. Summing~\eqref{eq:mark-order-limit} over all permutations $\sigma \in \mathfrak{S}_I$ for which each prescribed block of size $d_\alpha \ge 2$ ($\alpha = 1, \dots, r$) is contained in a single cycle of $\sigma$ (allowing several blocks to belong to the same cycle) matches every finite mixed power sum of the cycle-volume fractions $x_i = j_i / V$ to that of $\theta(s) p$:
\begin{equation}\label{eq:ewens-match}
  \lim_{L \to \infty} \E_s\!\left[\prod_{\alpha=1}^r \sum_{i \ge 0} \left(\frac{j_i}{V}\right)^{d_\alpha}\right]
  = \E\!\left[\prod_{\alpha=1}^r \sum_{i \ge 0} \bigl(\theta(s) p_i\bigr)^{d_\alpha}\right]
  \qquad (\forall d_1, \dots, d_r \ge 2).
\end{equation}
In particular, taking $r = 1$ and $d_1 = 2$ gives $P_{2,L} = \E_s[\sum_i (j_i/V)^2] \to \theta(s)^2\,\E[M_2] = \theta(s)^2/2$.

Consider the compact ordered sub-probability simplex
\[
  \Delta_{\le} = \Bigl\{x \in [0, 1]^{\Nat} : x_0 \ge x_1 \ge \cdots \ge 0,\ \sum_{i=0}^\infty x_i \le 1\Bigr\}
\]
equipped with the product topology. Allowing $\sum_i x_i \le 1$ is essential because microscopic cycles can carry mass $1 - \theta(s)$ outside the finite ranks. The algebra generated by $1$ and the power sums $x \mapsto \sum_{i \ge 0} x_i^d$ ($d \ge 2$) is continuous on $\Delta_\le$ (since $x_i \le (i+1)^{-1}$ gives uniform tail bounds $\sum_{i \ge m} x_i^d \le (m + 1)^{1-d}$ for all $m \ge 0$ and $d \ge 2$) and separates points of $\Delta_\le$: if two ordered sequences $x, y \in \Delta_\le$ share all power sums of orders $d \ge 2$, comparing $d$-th roots as $d \to \infty$ identifies the largest entry $x_0 = y_0$, subtracting $x_0^d$ removes one copy at a time, and induction identifies every rank with multiplicity. By the Stone--Weierstrass theorem on $\Delta_\le$, every continuous function on $\Delta_\le$ is uniformly approximated by linear combinations of mixed power-sum monomials of degrees $\ge 2$ (including the empty product $1$).

\begin{theorem}[Finite-rank Poisson--Dirichlet convergence]\label{thm:ranked}
There exists a finite threshold $s_0 > 0$ such that for every fixed real $s \ge s_0$, simultaneously along all integer side lengths $L = n + 3 \to \infty$,
\[
  \bigl(j_0 / V, \dots, j_{k-1} / V\bigr) \ \Longrightarrow\ \bigl(\theta(s) p_0, \dots, \theta(s) p_{k-1}\bigr)
\]
for every fixed integer $k \ge 0$, together with $P_{2,L} \to \theta(s)^2/2$, $N_m / V \to \theta(s)$, and vanishing mesoscopic return mass $\lim_{m \to \infty} \limsup_{L \to \infty} \Prb_s(m < \abs{C(0)} \le L^2) = 0$.
\end{theorem}

%% file: reduction.tex
\section{Winding Fluctuations and Path Reduction}\label{sec:reduction}

We now bring spatial displacements into the marked-cycle framework. First we prove asymptotically exact window formulas and reduce scalar winding convergence to mean-square concentration of a single-axis Bernoulli pin energy. Then we reduce full three-dimensional uniform-topology path convergence to mean-square concentration along two pin directions.

\subsection{Exposure identities and asymptotically exact winding windows}\label{subsec:windows}

Let $P \subseteq \Lambda_L$ be a deterministic set of phase-zero pins on a finite discrete-time swap circuit approximating $[0, s]$, and let $O$ denote the union of all space-time cycles disjoint from $P$. Conditioning only on the switches touching $O$ leaves the remaining gates independent before imposing the event that no further unmarked cycles appear. Consider an observable weight $J$ and a one-step current weight $g$ measurable with respect to the exposed region such that, for every closed union $U$ of space-time cycles disjoint from $P$ on which $J(U, \cdot) \ne 0$, every connected component of positive-probability transitions in the frozen circuit meets $P \cup U$ and the flow $g_U$ zeroed on $U$ is conserved in the frozen circuit. Comparing the realized frozen circuit to a one-step Dirichlet stopping operator yields the exact exposure-conditioned current identity
\begin{equation}\label{eq:exposure-id}
\begin{aligned}
  \E\bigl[J(O)\,\mathcal{Q}_P(O, g_O)\bigr]
  &+ 2\,\E\!\left[\sum_{C \in \mathrm{cyc}(O)} J(O \setminus C)\!\left(\sum_{z \in C} g_{O \setminus C}(z, \pi z)\right)^{\!2}\right] \\
  &= \E\bigl[J(O)\,\mathcal{E}_{\mathrm{Dir}}(O, g_O)\bigr],
\end{aligned}
\end{equation}
where $\mathcal{Q}_P(O, g_O)$ is the squared flow summed over the pin-to-pin arcs outside $O$, $\mathcal{E}_{\mathrm{Dir}}(O, g_O)$ is the one-step reference Dirichlet energy outside $O$, and in the second term both $J$ and $g$ are evaluated after omitting a single unmarked cycle $C \in \mathrm{cyc}(O)$. Crucially, the frozen clock realization is never resampled on revisit; the reference stopping operator enters solely as an algebraic comparison quantity on the right-hand side.

Iterating one-pin deletions and combining~\eqref{eq:exposure-id} with two-arc return bounds yields polylogarithmic upper bounds on all fixed integer moments of $\Phi_L$ and of the normalized squared pin-arc sum, as well as polylogarithmic-cutoff bounds for discarded ranks and short cycles. Specifically, for every fixed integer $j \ge 1$ there exists $k_j \in \Nat$ such that $\E_s[\Phi_L^j] \le (\log L)^{k_j}$ eventually, and the expected number of cycles with nonzero first-axis winding grows at most polylogarithmically in $L$.

When exchanging two mark connections in the switching comparison of Section~\ref{subsec:ewens}, the incoming lifted arc displacements attached to the marks can also change. Indexing each incoming displacement at its receiving mark and paying for the local perturbation inside a switching radius bounds the expectation discrepancy between the physical clock process and uniform reordering of the active mark set $S$ on bounded Lipschitz tests, without asserting conditional uniformity of the permutation given fixed arc displacements. Under uniform reordering $\sigma$ of $S$ with normalized incoming first-axis displacements $y_i \in \R$, setting $Z = \sum_{i \in S} y_i^2$ and $T = \sum_{i \in S} y_i$, the expected shuffled winding energy equals $(Z + T^2)/2$. Although $\sum_C D_C = 0$ over all cycles, the signed sum $T$ restricted to active marks need not vanish. On the good event where distinct marks do not reach one another within $2R_L$ steps and no mark belongs to a cycle of length in $(R_L, 2R_L]$, $T^2$ is bounded by the product of the number of winding cycles and the winding energy of omitted cycles (including both unmarked and short cycles), while exceptional events are estimated separately; for every fixed $r \in \Nat$, choosing $m = \lceil (\log L)^q \rceil$ with $q \in \Nat$ sufficiently large forces $(\log L)^r \E[T^2] \to 0$. Passing this bound back to the physical clock law yields the asymptotically exact window law.

\begin{proposition}[Finite-volume winding windows]\label{prop:finite-windows}
There exists $s_0 > 0$ such that for every fixed $s \ge s_0$, every fixed $0 < a \le b < 1$, and every integer $r \ge 0$,
\begin{equation}\label{eq:finite-window-log}
  \lim_{L \to \infty} (\log L)^r \left(\E_s[\Phi_L(a, b)] - 2\E_s[\Phi_L]\left((b - a) - \frac{b^2 - a^2}{2}\right)\right) = 0.
\end{equation}
In particular, for every real $K$, convergence of $\E_s[\Phi_L(a, b)]$ to $K((b - a) - (b^2 - a^2)/2)$ on any single fixed interval $0 < a < b < 1$ is equivalent to $2\E_s[\Phi_L] \to K$.
\end{proposition}

\subsection{Quartic permutation identity and variance transfer}\label{subsec:quartic}

To control the second moment and variance of $\Phi_L$, we evaluate the fourth-order cycle-energy expectation under a uniform random permutation $\sigma$ of any finite set $S$ with real entries $y : S \to \R$. Write $M(\sigma, y) = \sum_{B \in \mathrm{cyc}(\sigma)} (\sum_{i \in B} y_i)^2$, $Z = \sum_{i \in S} y_i^2$, and $T = \sum_{i \in S} y_i$. Counting all coincidence patterns among four indices $i, j, a, b \in S$ via the exact cycle-sharing weights (using the fact that a transposition on two elements outside an existing cycle leaves that cycle invariant) yields the exact finite combinatorial identity valid for every cardinality $\abs{S} \ge 0$:
\begin{equation}\label{eq:quartic-id}
  24\,\E_\sigma\bigl[M(\sigma, y)^2\bigr]
  = 13 Z^2 + 7 T^4 + 14 Z T^2 - 8 T \sum_{i \in S} y_i^3 - 2 \sum_{i \in S} y_i^4.
\end{equation}

For any Bernoulli pin density $\rho \in (0, 1]$, place independent phase-zero pins $P \sim \mathrm{Bern}(\rho)^{\Lambda_L}$ on $\Lambda_L$ independently of the clocks. For any direction $v \in \R^3$, define the normalized pin-arc energy
\begin{equation}\label{eq:pin-energy-def}
  Z_\rho(v) = \frac{1}{V} \sum_{x \in P} \bigl(v \cdot \Delta_{P}(x)\bigr)^2,
\end{equation}
where $\Delta_P(x) \in \Z^3$ is the lifted displacement accumulated along the frozen orbit from $x$ to its first positive return into $P$ (if $x$ is the sole pin on its cycle, $\Delta_P(x) = D_C$; cycles containing no pin are omitted). Set $c_L = 2\E_s[\Phi_L]$ and take the sparse rate $\rho_q(L) = \lceil (\log L)^q \rceil / V$. Comparing sampling with replacement to independent Bernoulli pins via one-pin deletion stability transfers~\eqref{eq:quartic-id} directly to the physical process.

\begin{proposition}[Fluctuation lower bound and scalar variance transfer]\label{prop:variance-transfer}
For all sufficiently large fixed $s > 0$, the following hold:
\begin{enumerate}
  \item \emph{Unconditional variance lower bound.} For every $r \in \Nat$ and $\varepsilon > 0$, eventually in $L$,
  \[
    (\log L)^r \bigl(7 c_L^2 - 24\Var_s(\Phi_L)\bigr) < \varepsilon.
  \]
  \item \emph{Exact variance transfer to independent pins.} For every fixed $r \in \Nat$ and every sufficiently large fixed $q \in \Nat$,
  \[
    \lim_{L \to \infty} (\log L)^r \Bigl(\E_s\bigl[Z_{\rho_q(L)}(e_0)\bigr] - c_L\Bigr) = 0,
    \qquad
    \lim_{L \to \infty} (\log L)^r \Bigl(24\E_s[\Phi_L^2] - 13\E_s\bigl[Z_{\rho_q(L)}(e_0)^2\bigr]\Bigr) = 0.
  \]
  Consequently, $24\Var_s(\Phi_L) - 7 c_L^2$ tracks $13\,\E_s[(Z_{\rho_q(L)}(e_0) - c_L)^2]$ up to arbitrary inverse powers of $\log L$.
  \item \emph{Scalar closure.} For every $K \ge 0$, the full scalar winding limit (weak convergence $\Phi_L \Rightarrow \Phi_\infty$, $\E_s[\Phi_L] \to K/2$, $\Var_s(\Phi_L) \to 7K^2/24$, uniform integrability of $\Phi_L^2$, and the rank-tail limit~\eqref{eq:rank-tail}) is equivalent to mean-square concentration of the single-axis pin energy:
  \begin{equation}\label{eq:bern-conc}
    \forall \text{ sufficiently large } q \in \Nat, \qquad
    \lim_{L \to \infty} \E_s\!\left[\bigl(Z_{\rho_q(L)}(e_0) - K\bigr)^2\right] = 0.
  \end{equation}
  It is also equivalent to $c_L \to K$ together with $\limsup_{L \to \infty} \E_s[\Phi_L^2] \le 13K^2/24$.
\end{enumerate}
\end{proposition}

\subsection{Stein permutation approximation and uniform path tightness}\label{subsec:path-reduction}

Permutation sums of the form $\sum_i c(i, \sigma(i))$ under a uniform permutation $\sigma$ arise in Hoeffding's combinatorial central limit theorem~\cite{Hoeffding1951}, with quantitative remainder bounds due to Bolthausen~\cite{Bolthausen1984} and a functional Stein-method version due to Barbour and Janson~\cite{BarbourJanson2009}. To lift scalar concentration to full three-dimensional trajectories in the uniform topology on $C([0,1], \R^3)$, we use Stein's method of exchangeable pairs~\cite{Stein1986} to derive explicit characteristic-function and fourth-moment bounds, and combine them with single-cycle Fourier detection and a maximal stopping inequality for shuffled prefixes.

\begin{lemma}[Stein characteristic-function and fourth-moment bounds]\label{lem:stein}
Let $I$ be a finite set, let $c : I \times I \to \R$ satisfy $\abs{c(i, j)} \le R$ for all $i, j$ and $\sum_{i, j \in I} c(i, j) = 0$, and let $X(\sigma) = \sum_{i \in I} c(i, \sigma(i))$ under a uniform random permutation $\sigma \in \mathfrak{S}_I$ with second moment $v = \E[X^2]$. Then for every phase $b \in \R$,
\begin{equation}\label{eq:stein-cf}
  \Bigl\lvert \E\bigl[\cos(X + b)\bigr] - \ee^{-v/2}\cos b \Bigr\rvert \le 12 R v,
\end{equation}
and the fourth moment obeys
\begin{equation}\label{eq:stein-fourth}
  \E[X^4] \le v\bigl(6v + 624 R^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
For a pair $(i, j) \in I^2$, let $\Delta_{ij}(\sigma) = X(\sigma \circ (i\,j)) - X(\sigma)$. Symmetry of the uniform permutation gives the exchangeable-pair identity $4\abs{I}\,\E[X f(X)] = \sum_{i,j} \E[\Delta_{ij}(f(X + \Delta_{ij}) - f(X))]$ and $4\abs{I}\,v = \sum_{i,j} \E[\Delta_{ij}^2]$. Coupling $\sigma$ to an independent uniform permutation $\tau$ by at most two transpositions to produce $\sigma'$ matching the images of $\tau$ at $i$ and $j$ changes $X$ by at most $8R$ while preserving $\Delta_{ij}(\sigma') = \Delta_{ij}(\tau)$. For any $f$ with $1$-Lipschitz derivative $g$ satisfying $\abs{f(y) - f(x) - (y-x)g(x)} \le (y-x)^2$, Taylor expansion adds $4Rv$ and the pair coupling adds $8Rv$, giving $\abs{\E[X f(X)] - v\,\E[g(X)]} \le 12 R v$. Differentiating $t \mapsto \ee^{(t^2-1)v/2}\E[\cos(tX + b)]$ over $[0, 1]$ yields~\eqref{eq:stein-cf}; applying the same coupling to $f(x) = x^3$ yields~\eqref{eq:stein-fourth}.
\end{proof}

Applying Lemma~\ref{lem:stein} to the three-dimensional incoming arc displacements $y_l \in \R^3$ ($l \in S$) attached to $m = \lceil (\log L)^q \rceil$ uniform marks (at a separation cutoff $R_L$ satisfying $L^2 \le R_L$ and $(2R_L)^a L \le V^a$ for a fixed integer $a > 0$) yields an empirical Fourier comparison on ranked mark blocks without assuming convergence of the $3 \times 3$ empirical Gram matrix $G = \sum_{l \in S} y_l y_l^{\mathsf T}$. By strict ordering $p_0 > p_1 > \cdots > 0$ under $\PD(1)$ (Section~\ref{subsec:stick-moments}) and Theorem~\ref{thm:ranked}, for any fixed $k$ and $\varepsilon > 0$ there exists $\eta > 0$ such that the top $k$ physical cycles are separated from each other and from the $(k+1)$-st cycle by at least $2\eta V$ with probability exceeding $1 - \varepsilon$. For sufficiently large $L$ with $R_L/V \le \eta$, on the good event where this rank separation holds and the combined sampling and defect errors (covering cycle mark counts, active-mark fraction, and exceptional indicators) lie below $\min(1, \eta)$, the top $k$ ranked mark blocks coincide with the true physical cycles and recover their exact three-dimensional endpoints $w_i = D_{C_i}/\sqrt{V}$.

Consequently, writing $x_i = j_i/V$, $h = \max(N_m/V, \sum_{i < k} x_i)$, and $t_i = x_i / h$, for every fixed $\alpha_i, \beta \in \R$ and $\zeta_i \in \R^3$ and every sufficiently large fixed $q$,
\begin{equation}\label{eq:phys-fourier}
  \lim_{L \to \infty} \left(\E_s\!\left[\cos\!\Bigl(\beta + \sum_{i < k} \alpha_i x_i + \sum_{i < k} \zeta_i \cdot w_i\Bigr)\right]
  - \E_s\!\left[\ee^{-Q/2} \cos\!\Bigl(\beta + \sum_{i < k} \alpha_i x_i\Bigr)\right]\right) = 0,
\end{equation}
where $Q = \sum_{i,j < k} (\delta_{ij} t_i - t_i t_j)\,\zeta_i^{\mathsf T} G \zeta_j \ge 0$ and the second expectation averages over both the clocks and the auxiliary marks. By L\'evy's continuity theorem, convergence in probability of $G \to K\Id$ implies joint convergence of the ranked fractions and three-dimensional endpoints to $((\theta p_i, X_i(1))_{i < k})$. Conversely, on the single largest mark block $B_0$ alone, letting $p_S = \abs{B_0}/\abs{S}$ denote its active-mark fraction, $p_\theta = \min(1, \abs{B_0}/(m\theta))$ the corresponding target fraction, $t(v) = \exp(-K\norm{v}^2 p_\theta(1-p_\theta)/2)$, and
\[
  H(v) = \frac{1}{4}\Bigl(\cos(\sqrt{2}\, v \cdot w_0) - 2 t(v)\cos(v \cdot w_0) + t(v)^2\Bigr),
\]
applying the mark-level Fourier comparison with the nonlinear phase shifts $\pm\arccos t(v)$ for the cross term and passing to physical endpoints shows that $\E_s[H(v)]$ is asymptotically $\frac{1}{4}\E_s[(\exp(-\frac{1}{2} p_S(1-p_S) v^{\mathsf T} G v) - t(v))^2]$. Testing just $H(e_0) + H(e_0 + e_1)$ and using coordinate permutation symmetry of the clock law detects every entry of the $3 \times 3$ matrix $G$.

To pass from endpoints to continuous paths in the uniform topology, we map bounded Lipschitz path tests of uniformly rooted physical trajectories $X_{L,i}$ onto step functions constructed by selecting an independent uniform mark in each ranked block and shuffling the incoming arc displacements across $S$. Finite-dimensional distributions at all rational times follow from the same Gram limit $G \to K\Id$. Asymptotic equicontinuity in probability of the shuffled step functions is governed by a fourth-moment maximal stopping inequality for uniform permutations.

\begin{lemma}[Nested-family maximal inequality]\label{lem:maximal}
Let $S$ be a nonempty finite set, let $w : S \to \R$ satisfy $\sum_{i \in S} w_i = 0$, and let $A \subseteq S$ satisfy $2\abs{A} \le \abs{S}$. For any nested family $\mathcal{F}$ of subsets of $A$ (meaning $B \subseteq C$ or $C \subseteq B$ for all $B, C \in \mathcal{F}$) and every $\varepsilon \ge 0$, writing $Y(B, \sigma) = \sum_{i \in B} w_{\sigma(i)}$,
\begin{equation}\label{eq:maximal-ineq}
  \varepsilon^4\,\Prb_\sigma\!\bigl(\exists B \in \mathcal{F},\ \abs{Y(B, \sigma)} > \varepsilon\bigr)
  \le 32\,\E_\sigma\bigl[Y(A, \sigma)^4\bigr].
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
For any $B \subseteq A \subseteq S$ and any function $f$ depending only on the restriction of $\sigma$ to $B$, exchanging an unobserved position in $A \setminus B$ with one in $S \setminus A$ yields the exact martingale-like continuation identity
\[
  (\abs{S} - \abs{B})\,\E_\sigma\bigl[f(\sigma) Y(A, \sigma)\bigr]
  = (\abs{S} - \abs{A})\,\E_\sigma\bigl[f(\sigma) Y(B, \sigma)\bigr].
\]
Let $E_B$ be the event that $B \in \mathcal{F}$ is the minimal set in the nested family with $\abs{Y(B, \sigma)} > \varepsilon$. Applying the continuation identity to $f = \1_{E_B} Y(B)^3$, using $2\abs{A} \le \abs{S}$ and the elementary inequality $4 x^3 y \le x^4 + 32 y^4$, and summing over the disjoint events $\{E_B\}_{B \in \mathcal{F}}$ gives~\eqref{eq:maximal-ineq}.
\end{proof}

Applying Lemma~\ref{lem:maximal} together with~\eqref{eq:stein-fourth} across $D + 1$ overlapping blocks of time width at most $2/D$ (each covering at most a fraction $3/D$ of the mark population) yields a per-block tail of $O_K(D^{-2}\varepsilon^{-4})$ and hence a total modulus-of-continuity tail of $O_K(D^{-1}\varepsilon^{-4})$ per rank and coordinate on the good event. Approximating any bounded Lipschitz functional $\varphi$ on $C([0,1], \R^3)^k$ by its oscillation-penalized envelope over mesh evaluations at spacing $1/D$ proves uniform tightness without requiring $\ell^1$ convergence of cycle sizes or higher-moment convergence of $G$. Combining this path closure with polarization of the $3 \times 3$ pin-arc matrix along $e_0$ and $e_0 + e_1$ produces our main structural reduction.

\begin{theorem}[Two-direction pin reduction]\label{thm:two-pin-reduction}
For all sufficiently large fixed $s > 0$ and every $K \ge 0$, the joint uniform-topology path limit~\eqref{eq:joint-limit} (for fixed ranks without $\Phi_L$) together with the full scalar winding limit~\eqref{eq:winding-moments}--\eqref{eq:rank-tail} holds if and only if, for every sufficiently large fixed $q \in \Nat$,
\begin{equation}\label{eq:two-pins}
  \lim_{L \to \infty} \E_s\!\left[\bigl(Z_{\rho_q(L)}(e_0) - K\bigr)^2 + \bigl(Z_{\rho_q(L)}(e_0 + e_1) - 2K\bigr)^2\right] = 0.
\end{equation}
Moreover, the positivity $K > 0$ is forced automatically by~\eqref{eq:two-pins} once the uniform lower bound of Section~\ref{sec:diffusivity} is established.
\end{theorem}

%% file: diffusivity.tex
\section{Diffusive Bounds and Identification of the Physical Coefficient}\label{sec:diffusivity}

We now turn from structural reductions to the core analytic problem: proving that the expected pin-arc energy $\E_s[Z_\rho(e_0)]$ is bounded uniformly away from $0$ and $\infty$, converges to a single positive limit $K > 0$ uniformly across pin densities from the wide-torus scale down to the sparse winding scale, and agrees with $\theta(s)\kappa(s)$ on $\Z^3$.

\subsection{Uniform lower bounds and lattice comparison}\label{subsec:lower-lattice}

To obtain a volume-independent positive lower bound on $\E_s[Z_\rho(e_0)]$, we decompose each discrete-time gate swap probability $q$ into a candidate indicator of probability $q/p$ and an independent conditional firing probability $p$ fixed by $s$. Sites whose local neighborhood contains an excess of candidate gates, an early swap, or a missing candidate direction, together with phase-zero vertices belonging to unmarked cycles, are treated as sparse obstacles; each site $x \in \Lambda_L$ is mapped to an obstacle-avoiding nearby port $\psi(x)$ at bounded average path cost. Evaluating a shifted periodic coordinate at $\psi(x)$ with a local Dirichlet correction and summing over $\Lambda_L$ leaves a deterministic volume term $V$, whose expectation Cauchy--Schwarz bounds via the expected reference Dirichlet energy and hence via twice the sum of the expected pin-arc energy and the expected unmarked-cycle winding energy. Before pin sampling, any cycle of length $\ell > V/Q$ is hit by independent Bernoulli pins of density $\rho$ with probability $1 - (1 - \rho)^\ell \ge 1 - \ee^{-\rho V / Q}$, while short unmarked cycles are controlled by the polylogarithmic bounds of Section~\ref{sec:reduction}. Taking the mesh spacing to zero yields a uniform floor across all densities with $\rho V \ge (\log L)^q$.

To link finite-volume pin means to the infinite-lattice conditional variance, write
\[
  v_s(j) = \int_{\Omega_\infty(s)} \bigl((\pi_s^j(0))_0\bigr)^2\,\mathrm{d}\Prb_s
  = \theta(s)\,\Var\!\bigl((\pi_s^j(0))_0 \mid \Omega_\infty(s)\bigr),
\]
where symmetry of the clock law ensures $\E_s[(\pi_s^j(0))_0 \mid \Omega_\infty(s)] = 0$. Define the geometric Abel average at mean time $m \ge 2$ by
\begin{equation}\label{eq:abel-geom}
  G_s(m) = \frac{1}{m^2} \sum_{j=0}^{\infty} v_s(j + 1)\left(1 - \frac{1}{m}\right)^j.
\end{equation}
On the torus of side $L$ with independent pins of density $\rho \in (0, 1]$, expanding $\E_s[Z_\rho(e_0)]$ by the length $j + 1$ of a pin-to-pin arc decomposes $\E_s[Z_\rho(e_0)]$ into $\sum_{j=0}^{V-1} \rho^2 (1 - \rho)^j\,\E_s[\xi^{(j+1)}_0(0)^2 \1_{\{\abs{C(0)} > j\}}]$ plus the solitary-pin cycle correction $\E_s[\sum_C \rho \abs{C}(1 - \rho)^{\abs{C}} D_{C,0}^2 / V]$. On $\Z^3$, splitting displacement time $t$ into $\lfloor t/2 \rfloor$ and $t - \lfloor t/2 \rfloor$ across iterated-squaring intervals $[b, b^2)$ and applying conditional return estimates gives power-law decay for the normalized gap between the stopped second moment and $v_s(t)$ divided by $t$. Comparing the torus side $L_m = N(m) + 3$ with $N(m) \ge m^8$ at density $\rho = 1/m$ to $\Z^3$ up to cutoff $M = m^2$ connects the wide-torus pin mean directly to $G_s(m)$.

Because the increments along an infinite cycle are strictly stationary under $\Prb_s(\,\cdot \mid \Omega_\infty(s))$, subadditivity of $j \mapsto \sqrt{v_s(j)}$ yields both an a priori linear bound $v_s(j) = O(j)$ and a uniform local modulus $\abs{v_s(n+h) - v_s(n)} = O(n\sqrt{\varepsilon})$ for $0 \le h \le \varepsilon n$, from which a Karamata-style Tauberian argument~\cite[Section~1.7]{BGT1987} recovers the ordinary limit $v_s(j)/j \to K$ directly from $G_s(m) \to K$.

\begin{proposition}[Positive floor and wide-torus diffusivity criterion]\label{prop:lattice-diagonal}
For all sufficiently large fixed $s > 0$:
\begin{enumerate}
  \item There exists $b = b(s) > 0$ such that $2\E_s[\Phi_L] \ge b$, $\E_s[Z_{\rho_q(L)}(e_0)] \ge b$ (for every sufficiently large fixed $q$), $\E_s[Z_{1/m}(e_0)]$ on side $m^8 + 3$ is at least $b$, and $G_s(m) \ge b$, all eventually in $L$ and $m$. In particular, $\Var_s(\Phi_L)$ and every fixed window $\E_s[\Phi_L(a, b)]$ ($0 < a < b < 1$) are bounded uniformly away from zero.
  \item For every sequence $N(m) \ge m^8$, $\lim_{m \to \infty} (\E_s[Z_{1/m}^{(N(m)+3)}(e_0)] - G_s(m)) = 0$. Consequently, the physical lattice diffusivity condition $K = \theta(s)\kappa > 0$ with $\lim_{j \to \infty} v_s(j)/j = K$ holds if and only if $K > 0$ and $\lim_{m \to \infty} \E_s[Z_{1/m}^{(N(m)+3)}(e_0)] = K$.
\end{enumerate}
\end{proposition}

\subsection{Dyadic current bands and diffusive lattice variance}\label{subsec:bands}

Polylogarithmic moment bounds cannot by themselves rule out logarithmic growth of $\E_s[Z_\rho(e_0)]$ or of $v_s(j)/j$. To eliminate all logarithmic factors, we analyze the unmarked-cycle current field $F_d(x)$ (the sum of signed bond crossings along axis $d$ over all legs belonging to cycles that avoid the pin set) filtered against spatial tent kernels of dyadic width $T = 2^i$.

Writing $P_T F$ for the normalized spatial tent average of width $T = 2^i$, define the band energy $A_i(W, \rho) = \E[T^2 \sum_{x \in \Lambda_L} (P_T F(x))^2]$ on $\Lambda_L$ with pin set $W \cup P_\rho$ (where $W$ is deterministic and $P_\rho \sim \mathrm{Bern}(\rho)^{\Lambda_L}$). For widths above a polylogarithmic scale $b = 2^k \ge (\log L)^q$ with $b^{800} \le T \le L/16$, $b^{800} \le \rho V$, and $W$ containing the auxiliary diagonal line of points indexed by $0 \le j \le 2 b^2$, we differentiate the discounted resolvent trace of the unmarked-cycle current in the discount parameter $r \in [L^{-2}, 4^{-2k}]$ (where $4^{-2k} = b^{-4}$). The long-time regime $r \in [0, L^{-2}]$ is absorbed into the trace test cost; in the intermediate regime $r \in [L^{-2}, b^{-4}]$, the derivative splits into a spatial gradient product controlled by Green-function decay and dual-norm bounds; and in the short-time regime $r \ge b^{-4}$, a discrete maximum principle for $r G_r$ localizes the correlation radius so that disjoint patches decorrelate up to exponentially small errors. This gives the power-saving decay $A_i(W, \rho) \le V / 2^k$.

For intermediate widths $T \ge J$ (such as bands $2^{800k} \le T \le 2^{801k}$) and an auxiliary pin-scale exponent $l$ satisfying $(\log L)^q \le 2^l$, $2^{800l} \le \rho V$, and $\abs{W} \le L$, comparing the current on $\Lambda_L$ with a smaller auxiliary torus of side polynomial in $T$ transfers decay of order $14 V / 2^{\min(k, l)}$, while smaller widths are controlled by a separate coarse bound; translating the auxiliary deterministic line $W$ across $\Lambda_L$ then eliminates $W$ completely using the independent pin survival weights $(1 - \rho)^{\abs{C}}$. Thus, for every fixed exponent $k \in \Nat$, there exists $q \in \Nat$ such that across the admissible density region
\begin{equation}\label{eq:region-def}
  \mathcal{R}_{e,q}(L) = \Bigl\{\rho \in (0, 1] : (\log L)^q \le \rho V,\ \rho^e L \le 1\Bigr\}
  \qquad (e \ge 1),
\end{equation}
letting $i_{\max}(L)$ satisfy $16 \cdot 2^{i_{\max}(L)} \le L \le 32 \cdot 2^{i_{\max}(L)}$, the weighted dyadic band sum $\sum_{i=0}^{i_{\max}(L)} (i + 1)^k A_i(\varnothing, \rho) / V$ is uniformly bounded and its high-scale tail $\sum_{i=J}^{i_{\max}(L)} (i + 1)^k A_i(\varnothing, \rho) / V$ vanishes uniformly as $L \to \infty$ followed by $J \to \infty$.

Writing $g = f \circ \psi$ for an obstacle-avoiding spatial test function and $c$ for its reference coarse average, we decompose the current pairing as
\[
  \langle F, g - c \rangle = \langle F, g - P_{2^h}^2 g \rangle + \langle F, P_{2^h}^2 g - c \rangle,
\]
retaining the local difference $\langle F, g - P_{2^h}^2 g \rangle$ at width $2^h$ while bounding the squared smoothed residual $\abs{\langle F, P_{2^h}^2 g - c \rangle}^2$ by the obstacle-weighted Dirichlet energy of $f$ times a random factor $C_h$ combining the samplewise weighted dyadic tail above scale $h$ and an additional high-scale cost term proportional to $2^{1-h}$, whose normalized expectation $\E[C_h]/V$ vanishes as $L \to \infty$ followed by $h \to \infty$. Applying this pairing to the discrete-time harmonic corrector equation removes the logarithmic loss in the energy upper bound and yields two-sided diffusive bounds on $\Z^3$.

\begin{proposition}[Uniform upper bound and two-sided lattice diffusion]\label{prop:diffusive}
For all sufficiently large fixed $s > 0$:
\begin{enumerate}
  \item There exist $q \in \Nat$ and $A < \infty$ such that for every fixed integer $e \ge 1$, eventually in $L$, $\E_s[Z_\rho(e_0)] \le A$ uniformly over all $\rho \in \mathcal{R}_{e,q}(L)$. In particular, $2\E_s[\Phi_L]$, $\E_s[Z_{\rho_q(L)}(e_0)]$, $\E_s[Z_{1/m}^{(m^8+3)}(e_0)]$, and $G_s(m)$ are all uniformly bounded above.
  \item There exist constants $0 < c \le C < \infty$ depending only on $s$ such that for every integer $j \ge 0$,
  \[
    c j \le \Var\!\bigl((\pi_s^j(0))_0 \mid \Omega_\infty(s)\bigr) \le C j.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Part~(1) combines the spatial current pairing with a fourth-moment truncation of the aggregate unmarked displacement on the discrete mesh before taking the mesh spacing to zero at fixed $(L, \rho)$. For part~(2), stationarity of increments along an infinite cycle yields subadditivity of $j \mapsto \sqrt{v_s(j)}$, so the uniform upper bound $G_s(m) \le A$ implies $v_s(j) \le D j$ for all $j \ge 0$ and a constant $D > 0$. Subdividing $j$ in multiples of $n$ gives $v_s(j) \le 2 D n + 2 v_s(n) j^2 / n^2$; substituting this into $G_s(m n)$ with $m > 1$ fixed large enough that both $2 D / m \le b/4$ and the lower bound $G_s(m n) \ge b$ of Proposition~\ref{prop:lattice-diagonal} hold forces $v_s(n) \ge \frac{b}{16 m} n$ for all $n \ge 1$. Dividing by $\theta(s) > 0$ completes the proof.
\end{proof}

\subsection{Huber-clipped harmonic correctors and two-volume convergence}\label{subsec:corrector}

Having trapped $\E_s[Z_\rho(e_0)]$ between positive constants $b$ and $A$, we prove that its value is asymptotically independent of both the torus side length $L$ and the pin density $\rho \in \mathcal{R}_{e,q}(L)$. The key obstacle in proving uniqueness of the local harmonic corrector in a disordered space-time environment without a priori $L^\infty$ bounds or Moser iteration is controlling large fluctuations of the corrector potential $u$. We resolve this via a two-scale Huber truncation whose linear tails cancel identically.

For $t \ge 0$, define the clipping map $c_t(x) = \max(-t, \min(x, t))$ and the Huber quadratic $h_t(x) = 2 c_t(x) x - c_t(x)^2$ (twice Huber's loss~\cite{Huber1964} at threshold $t$), which equals $x^2$ for $\abs{x} \le t$ and $2 t \abs{x} - t^2$ for $\abs{x} \ge t$. For radius $r \ge 1$ and contraction factor $d \in [0, 1]$, define the cap difference and its derivative by
\begin{equation}\label{eq:huber-cap}
  \psi_{r,d}(x) = h_{dr}(x) - d\, h_r(x), \qquad
  \psi'_{r,d}(x) = 2 c_{dr}(x) - 2 d\, c_r(x).
\end{equation}

\begin{lemma}[Linear-tail cancellation and interior gradient estimate]\label{lem:huber}
For every $r \ge 1$ and $d \in [0, 1]$:
\begin{enumerate}
  \item $\psi_{r,d}(x) = \psi_{r,d}(c_r(x))$ for all $x \in \R$; in particular, $\psi_{r,d}(x) = d(1 - d) r^2$ is identically constant on $\abs{x} \ge r$, with $\abs{\psi_{r,d}(x)} \le 4 d r^2$, $\abs{\psi_{r,d}(y) - \psi_{r,d}(x)} \le 4 d r \abs{y - x}$, and
  \begin{equation}\label{eq:cap-curv}
    \bigl(c_{dr}(y) - c_{dr}(x)\bigr)^2 \le \psi_{r,d}(y) - \psi_{r,d}(x) - \psi'_{r,d}(x)(y - x) + d(y - x)^2.
  \end{equation}
  \item Let $P$ be the doubly stochastic one-step transition operator of a finite random swap circuit (so $\sum_z (Pa)(z) = \sum_z a(z)$), and let $u_y$ be a family of local harmonic corrector potentials ($P u_y = u_y$ on the cutoff interior) indexed by normalized coordinates $x_y$ with cutoff weight $\eta(z) = (1 - \norm{z}^2)_+^2$ and pointwise support overlap at most $A$, where every positive-probability transition touching the support satisfies either $(x' = x,\, w = 0)$ or $(c \ge 1,\, \abs{w_i} \le 1,\, x' = x + w/r)$ with transition weight $c \ge 0$ everywhere. Let $E_y \ge 0$ be the expected sum of $c + (\Delta u_y)^2$ over transitions touching the support of $y$, and let $L_y$ be the expected $\eta(x_y)$-weighted squared increment of $c_{dr}(u_y)$ across transitions. If the aggregated spatial trial fields $U_i = \sum_y r^{-1}\partial_i \eta(x_y)\,\psi_{r,d}(u_y)$ ($i \in \{0, 1, 2\}$) satisfy the squared current-pairing bound $\mathcal{F}_i(U_i)^2 \le M_i\,\mathcal{D}(U_i)$ against the $w_i$-weighted transition drift $\mathcal{F}_i$ and circuit Dirichlet energy $\mathcal{D}$ with $M_i \ge 0$, then
  \begin{equation}\label{eq:interior-energy}
    \sum_y L_y \le d\left(500 A \sum_{i=0}^2 M_i + 2501 \sum_y E_y\right).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \def\xzero{0.95}
  \def\xspan{6.00}
  \def\yzero{0.75}
  \def\yspan{4.40}
  \def\ymax{2.00}

  \fill[prlfill!65]
    ({\xzero + 0.25*\xspan}, \yzero) rectangle ({\xzero + 0.75*\xspan}, {\yzero + \yspan});
  \draw[prlchar!55,densely dotted,line width=0.55pt]
    ({\xzero + 0.25*\xspan}, \yzero) -- ({\xzero + 0.25*\xspan}, {\yzero + \yspan});
  \draw[prlchar!55,densely dotted,line width=0.55pt]
    ({\xzero + 0.75*\xspan}, \yzero) -- ({\xzero + 0.75*\xspan}, {\yzero + \yspan});

  \draw[prlchar,densely dashed,line width=0.95pt]
    ({\xzero + 0.00*\xspan}, {\yzero + (1.75/\ymax)*\yspan}) --
    ({\xzero + 0.375*\xspan}, {\yzero + (0.25/\ymax)*\yspan})
    plot[domain=-0.5:0.5,samples=31]
      ({\xzero + ((\x + 2)/4)*\xspan}, {\yzero + ((\x*\x)/\ymax)*\yspan}) --
    ({\xzero + 1.00*\xspan}, {\yzero + (1.75/\ymax)*\yspan});

  \draw[prlcrim,dotted,line width=1.1pt]
    ({\xzero + 0.00*\xspan}, {\yzero + (1.50/\ymax)*\yspan}) --
    ({\xzero + 0.25*\xspan}, {\yzero + (0.50/\ymax)*\yspan})
    plot[domain=-1:1,samples=41]
      ({\xzero + ((\x + 2)/4)*\xspan}, {\yzero + ((0.5*\x*\x)/\ymax)*\yspan}) --
    ({\xzero + 1.00*\xspan}, {\yzero + (1.50/\ymax)*\yspan});

  \draw[prlblue,line width=1.35pt]
    ({\xzero + 0.00*\xspan}, {\yzero + (0.25/\ymax)*\yspan}) --
    ({\xzero + 0.25*\xspan}, {\yzero + (0.25/\ymax)*\yspan})
    plot[domain=-1:-0.5,samples=21]
      ({\xzero + ((\x + 2)/4)*\xspan}, {\yzero + ((-\x - 0.25 - 0.5*\x*\x)/\ymax)*\yspan})
    plot[domain=-0.5:0.5,samples=25]
      ({\xzero + ((\x + 2)/4)*\xspan}, {\yzero + ((0.5*\x*\x)/\ymax)*\yspan})
    plot[domain=0.5:1,samples=21]
      ({\xzero + ((\x + 2)/4)*\xspan}, {\yzero + ((\x - 0.25 - 0.5*\x*\x)/\ymax)*\yspan}) --
    ({\xzero + 1.00*\xspan}, {\yzero + (0.25/\ymax)*\yspan});

  \fill[prlblue] ({\xzero + 0.25*\xspan}, {\yzero + (0.25/\ymax)*\yspan}) circle (2.0pt);
  \fill[prlblue] ({\xzero + 0.75*\xspan}, {\yzero + (0.25/\ymax)*\yspan}) circle (2.0pt);

  \draw[black,line width=0.7pt] (\xzero, \yzero) rectangle ({\xzero+\xspan}, {\yzero+\yspan});

  \foreach \xv in {0, 0.25, 0.5, 0.75, 1.0} {
    \draw[black,line width=0.55pt] ({\xzero + \xv*\xspan}, \yzero) -- ++(0, 0.13);
    \draw[black,line width=0.55pt] ({\xzero + \xv*\xspan}, {\yzero+\yspan}) -- ++(0, -0.13);
  }
  \foreach \xv in {0.125, 0.375, 0.625, 0.875} {
    \draw[black,line width=0.4pt] ({\xzero + \xv*\xspan}, \yzero) -- ++(0, 0.07);
    \draw[black,line width=0.4pt] ({\xzero + \xv*\xspan}, {\yzero+\yspan}) -- ++(0, -0.07);
  }
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.00*\xspan}, \yzero) {$-2$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.25*\xspan}, \yzero) {$-1$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.50*\xspan}, \yzero) {$0$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.75*\xspan}, \yzero) {$1$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 1.00*\xspan}, \yzero) {$2$};

  \foreach \yv in {0, 0.5, 1.0, 1.5, 2.0} {
    \draw[black,line width=0.55pt] (\xzero, {\yzero + (\yv/\ymax)*\yspan}) -- ++(0.13, 0);
    \draw[black,line width=0.55pt] ({\xzero+\xspan}, {\yzero + (\yv/\ymax)*\yspan}) -- ++(-0.13, 0);
  }
  \foreach \yv in {0.25, 0.75, 1.25, 1.75} {
    \draw[black,line width=0.4pt] (\xzero, {\yzero + (\yv/\ymax)*\yspan}) -- ++(0.07, 0);
    \draw[black,line width=0.4pt] ({\xzero+\xspan}, {\yzero + (\yv/\ymax)*\yspan}) -- ++(-0.07, 0);
  }
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.0/\ymax)*\yspan}) {$0$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0.5/\ymax)*\yspan}) {$0.5$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (1.0/\ymax)*\yspan}) {$1.0$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (1.5/\ymax)*\yspan}) {$1.5$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (2.0/\ymax)*\yspan}) {$2.0$};

  \node[font=\footnotesize,below=13pt] at ({\xzero + 0.5*\xspan}, \yzero)
    {Normalized corrector $x / r$};
  \node[font=\footnotesize,rotate=90,anchor=south] at ({\xzero - 0.82}, {\yzero + 0.5*\yspan})
    {Truncation value ($r = 1,\, d = 1/2$)};

  \node[anchor=north west,font=\footnotesize\bfseries] at ({\xzero + 0.16}, {\yzero + \yspan - 0.12}) {(a)};

  \draw[prlchar,densely dashed,line width=0.95pt]
    ({\xzero + 0.30*\xspan}, {\yzero + 0.87*\yspan}) -- ({\xzero + 0.38*\xspan}, {\yzero + 0.87*\yspan});
  \node[font=\scriptsize,text=prlchar,anchor=west]
    at ({\xzero + 0.40*\xspan}, {\yzero + 0.87*\yspan}) {$h_{1/2}(x)$};

  \draw[prlcrim,dotted,line width=1.1pt]
    ({\xzero + 0.30*\xspan}, {\yzero + 0.76*\yspan}) -- ({\xzero + 0.38*\xspan}, {\yzero + 0.76*\yspan});
  \node[font=\scriptsize,text=prlcrim,anchor=west]
    at ({\xzero + 0.40*\xspan}, {\yzero + 0.76*\yspan}) {$\tfrac{1}{2} h_1(x)$};

  \draw[prlblue,line width=1.3pt]
    ({\xzero + 0.30*\xspan}, {\yzero + 0.65*\yspan}) -- ({\xzero + 0.38*\xspan}, {\yzero + 0.65*\yspan});
  \node[font=\scriptsize,text=prlblue,anchor=west]
    at ({\xzero + 0.40*\xspan}, {\yzero + 0.65*\yspan}) {$\psi_{1,1/2}(x)$};

  \node[font=\scriptsize,text=prlblue,anchor=south]
    at ({\xzero + 0.87*\xspan}, {\yzero + (0.28/\ymax)*\yspan}) {flat $1/4$};
\end{scope}

\begin{scope}
  \def\xzero{8.55}
  \def\xspan{6.00}
  \def\yzero{0.75}
  \def\yspan{4.40}

  \fill[prlfill]
    plot[domain=2:10,samples=41]
      ({\xzero + ((\x - 2)/8)*\xspan}, {\yzero + ((3*\x - 2.2*ln(\x))/30)*\yspan}) --
    ({\xzero + \xspan}, {\yzero + ((10/9)/30)*\yspan}) --
    ({\xzero}, {\yzero + ((2/9)/30)*\yspan}) -- cycle;

  \draw[prlchar,dotted,line width=0.8pt]
    ({\xzero}, {\yzero + (6/30)*\yspan}) -- ({\xzero + \xspan}, {\yzero + \yspan});

  \draw[prlblue,line width=1.25pt]
    plot[domain=2:10,samples=41]
      ({\xzero + ((\x - 2)/8)*\xspan}, {\yzero + ((3*\x - 2.2*ln(\x))/30)*\yspan});

  \draw[prlblue,line width=1.1pt]
    ({\xzero}, {\yzero + ((2/9)/30)*\yspan}) -- ({\xzero + \xspan}, {\yzero + ((10/9)/30)*\yspan});

  \draw[prlcrim,densely dashed,line width=1.05pt]
    ({\xzero}, {\yzero + ((2/8)/30)*\yspan}) -- ({\xzero + \xspan}, {\yzero + ((10/8)/30)*\yspan});

  \draw[prlcrim,<->,line width=0.95pt]
    ({\xzero + ((7.2-2)/8)*\xspan}, {\yzero + (1.15/30)*\yspan}) --
    ({\xzero + ((7.2-2)/8)*\xspan}, {\yzero + (17.00/30)*\yspan});
  \fill[prlcrim] ({\xzero + ((7.2-2)/8)*\xspan}, {\yzero + (0.90/30)*\yspan}) circle (2.0pt);
  \fill[prlblue] ({\xzero + ((7.2-2)/8)*\xspan}, {\yzero + (17.26/30)*\yspan}) circle (2.0pt);

  \draw[black,line width=0.7pt] (\xzero, \yzero) rectangle ({\xzero+\xspan}, {\yzero+\yspan});

  \foreach \xv in {2, 4, 6, 8, 10} {
    \draw[black,line width=0.55pt] ({\xzero + ((\xv - 2)/8)*\xspan}, \yzero) -- ++(0, 0.13);
    \draw[black,line width=0.55pt] ({\xzero + ((\xv - 2)/8)*\xspan}, {\yzero+\yspan}) -- ++(0, -0.13);
  }
  \foreach \xv in {3, 5, 7, 9} {
    \draw[black,line width=0.4pt] ({\xzero + ((\xv - 2)/8)*\xspan}, \yzero) -- ++(0, 0.07);
    \draw[black,line width=0.4pt] ({\xzero + ((\xv - 2)/8)*\xspan}, {\yzero+\yspan}) -- ++(0, -0.07);
  }
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.00*\xspan}, \yzero) {$2$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.25*\xspan}, \yzero) {$4$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.50*\xspan}, \yzero) {$6$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 0.75*\xspan}, \yzero) {$8$};
  \node[font=\scriptsize,below=2pt] at ({\xzero + 1.00*\xspan}, \yzero) {$10$};

  \foreach \yv in {0, 10, 20, 30} {
    \draw[black,line width=0.55pt] (\xzero, {\yzero + (\yv/30)*\yspan}) -- ++(0.13, 0);
    \draw[black,line width=0.55pt] ({\xzero+\xspan}, {\yzero + (\yv/30)*\yspan}) -- ++(-0.13, 0);
  }
  \foreach \yv in {5, 15, 25} {
    \draw[black,line width=0.4pt] (\xzero, {\yzero + (\yv/30)*\yspan}) -- ++(0.07, 0);
    \draw[black,line width=0.4pt] ({\xzero+\xspan}, {\yzero + (\yv/30)*\yspan}) -- ++(-0.07, 0);
  }
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (0/30)*\yspan}) {$0$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (10/30)*\yspan}) {$10$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (20/30)*\yspan}) {$20$};
  \node[font=\scriptsize,left=2pt] at (\xzero, {\yzero + (30/30)*\yspan}) {$30$};

  \node[font=\footnotesize,below=13pt] at ({\xzero + 0.5*\xspan}, \yzero)
    {System scale $\log L$};
  \node[font=\footnotesize,rotate=90,anchor=south] at ({\xzero - 0.72}, {\yzero + 0.5*\yspan})
    {Inverse pin density $\log(1/\rho)$};

  \node[anchor=north west,font=\footnotesize\bfseries] at ({\xzero + 0.16}, {\yzero + \yspan - 0.12}) {(b)};

  \draw[prlchar,dotted,line width=0.95pt]
    ({\xzero + 0.05*\xspan}, {\yzero + 0.84*\yspan}) -- ({\xzero + 0.13*\xspan}, {\yzero + 0.84*\yspan});
  \node[font=\scriptsize,text=prlchar,anchor=west]
    at ({\xzero + 0.15*\xspan}, {\yzero + 0.84*\yspan}) {$\rho V = 1$};

  \draw[prlblue,line width=1.2pt]
    ({\xzero + 0.05*\xspan}, {\yzero + 0.74*\yspan}) -- ({\xzero + 0.13*\xspan}, {\yzero + 0.74*\yspan});
  \node[font=\scriptsize,text=prlblue,anchor=west]
    at ({\xzero + 0.15*\xspan}, {\yzero + 0.74*\yspan}) {$\rho V = (\log L)^q$};

  \draw[prlcrim,densely dashed,line width=1.0pt]
    ({\xzero + 0.05*\xspan}, {\yzero + 0.64*\yspan}) -- ({\xzero + 0.13*\xspan}, {\yzero + 0.64*\yspan});
  \node[font=\scriptsize,text=prlcrim,anchor=west]
    at ({\xzero + 0.15*\xspan}, {\yzero + 0.64*\yspan}) {$\rho = L^{-1/8}$};

  \node[font=\scriptsize,text=prlblue,align=center]
    at ({\xzero + 0.36*\xspan}, {\yzero + 0.21*\yspan})
    {$\mathcal{R}_{9,q}$:\\[-1pt]uniform $\E[Z_\rho] \to K$};
  \node[font=\scriptsize,text=prlcrim,anchor=west,align=left]
    at ({\xzero + 0.69*\xspan}, {\yzero + 0.30*\yspan}) {Cauchy\\[-1pt]bridge};
\end{scope}
\end{tikzpicture}
\caption{Two-scale diffusivity identification. \textbf{(a)}~Huber truncation $h_{1/2}(x)$ (dashed) and $\tfrac{1}{2} h_1(x)$ (dotted) grow linearly as $\abs{x} \to \infty$, while their cap difference $\psi_{1,1/2}(x) = h_{1/2}(x) - \tfrac{1}{2} h_1(x)$ (solid) cancels the linear tails identically and saturates at $1/4$ for $\abs{x} \ge 1$ (Lemma~\ref{lem:huber}). \textbf{(b)}~Admissible density wedge $\mathcal{R}_{9,q}(L)$ from~\eqref{eq:region-def} (shaded, drawn with the smooth upper boundary $\rho V = (\log L)^q$ at illustrative $q = 2.2$; Theorem~\ref{thm:diffusivity} applies for a sufficiently large integer $q$), uniting the wide-torus lattice asymptote $\rho = L^{-1/8}$ (dashed crimson, asymptotic to $L = m^8 + 3, \rho = 1/m$ governing $\theta\kappa$) with the sparse winding regime $\rho_q(L) = \lceil(\log L)^q\rceil/V$ (near the solid blue boundary, governing $2\E_s[\Phi_L]$) via the two-volume Cauchy comparison of Theorem~\ref{thm:diffusivity}.}
\label{fig:huber-region}
\end{figure}

To compare two experiments $(L_1, \rho_1)$ and $(L_2, \rho_2)$ with $\rho_j \in \mathcal{R}_{e,q}(L_j)$ and common discrete time-mesh refinement $m$, we introduce a fair binary sign $\tau \in \{-1, +1\}$ selecting the experiment at random and read both realizations from independent uniform roots through a local candidate-and-firing window $\mathcal{F}$ of radius $H$ satisfying $2H < \min(L_1, L_2)$ that omits the pins. Because the window distribution is identical across volumes while disjoint windows decorrelate, $\E[\tau \mid \mathcal{F}] = 0$. On any event $J$ certifying local regularity (single-candidate time slots, bounded backward/forward excursions, and exact local identification of pin-free short cycles), setting $p_{\mathcal{F}} = \E[\1_J \mid \mathcal{F}]$ and $q_{\mathcal{F}} = \E[\tau \1_J \mid \mathcal{F}]$, the balanced weight $W = \1_J(p_{\mathcal{F}} \tau - q_{\mathcal{F}})$ satisfies $\E[W \mid \mathcal{F}] = 0$, $\abs{W} \le 2$, and $\E\abs{\tau - W} \le 4\Prb(J^{\mathrm c})$, avoiding division by small cell probabilities.

A multiscale averaging argument on three-dimensional boxes establishes sublinear growth of the conditional signed differences of the obstacle-avoiding anchor potential, and applying Lemma~\ref{lem:huber} to the $W$-mixed corrector potentials forces the inner-box $L^1$ norm of the signed conditional gradients across matched local windows to be arbitrarily small. Smoothing the local scores by the doubled tent operator $P_{2^h}^2$ expresses their sum as the good-event reference energy plus twice the smoothing error, connecting the inner-box gradient comparison directly to $\E_s[Z_{\rho_1}(e_0)] - \E_s[Z_{\rho_2}(e_0)]$. Consequently, the expected pin-arc energy is Cauchy across all volume-density pairs in $\mathcal{R}_{e,q}(L)$.

\begin{theorem}[Uniform diffusivity limit and physical identification]\label{thm:diffusivity}
There exists $s_0 > 0$ such that for every fixed real $s \ge s_0$ there exist a unique constant $K = K(s) > 0$ and an exponent $q \in \Nat$ such that:
\begin{enumerate}
  \item For every fixed integer $e \ge 1$ and every $\varepsilon > 0$, eventually in $L$,
  \[
    \sup_{\rho \in \mathcal{R}_{e,q}(L)} \Bigl\lvert \E_s\bigl[Z_\rho(e_0)\bigr] - K \Bigr\rvert \le \varepsilon.
  \]
  \item The wide-torus diagonal ($L = m^8 + 3$, $\rho = 1/m$, lying in $\mathcal{R}_{9,q}(L)$ eventually in $m$) identifies $K = \theta(s)\kappa(s)$ with the unique limiting conditional lattice variance rate $\lim_{k \to \infty} \Var((\pi_s^k(0))_0 \mid \Omega_\infty(s)) / k = \kappa(s) > 0$.
  \item The sparse winding boundary ($\rho_i(L) = \lceil (\log L)^i \rceil / V$, lying in $\mathcal{R}_{1,q}(L)$ eventually in $L$ for each fixed integer $i \ge q$) identifies $\lim_{L \to \infty} \E_s[\Phi_L] = K/2$, the fixed-width window limit~\eqref{eq:window-limit}, and $\liminf_{L \to \infty} \Var_s(\Phi_L) \ge 7K^2/24$.
\end{enumerate}
\end{theorem}

%% file: concentration.tex
\section{Mean-Square Concentration and Closure of the Main Theorem}\label{sec:concentration}

Theorem~\ref{thm:diffusivity} establishes convergence of expectations $\E_s[Z_\rho(e_0)] \to K$ and $2\E_s[\Phi_L] \to K$, while Theorem~\ref{thm:two-pin-reduction} reduces the full joint scaling limit to mean-square concentration of $Z_{\rho_q(L)}(e_0)$ around $K$ and of $Z_{\rho_q(L)}(e_0 + e_1)$ around $2K$. In this section we prove both mean-square limits and complete all remaining assertions of Theorem~\ref{thm:main}.

\subsection{Unmarked mixed-moment upper bound}\label{subsec:mixed-upper}

Fix a direction $v \in \{e_0, e_0 + e_1\}$ and place independent phase-zero pins $P \sim \mathrm{Bern}(\rho)^{\Lambda_L}$. Alongside the pin-arc energy $Z = Z_\rho(v)$ of~\eqref{eq:pin-energy-def}, define the scaled squared aggregate displacement of all unmarked cycles:
\begin{equation}\label{eq:unmarked-H-def}
  H = \rho \left(\sum_{C \cap P = \varnothing} v \cdot D_C\right)^2.
\end{equation}
Notice that the sum inside the square adds the signed displacements of all unmarked cycles \emph{before} squaring, preserving inter-cycle cancellation.

Replacing the binary experiment sign $\tau$ in the two-volume comparison of Section~\ref{subsec:corrector} by an arbitrary translation-invariant bounded zero-mean test function $f$ (which may depend on all pins, candidate gates, and realized firings) shows that the volume-normalized discrete reference energy $F = G/V$ decorrelates from every such test and therefore converges in $L^1$ to $K$ (for $v = e_0$) or $2K$ (for $v = e_0 + e_1$) along $\mathcal{R}_{1,Q}(L)$ as the discrete mesh is refined at fixed $(L, \rho)$ followed by $L \to \infty$. To pass from $L^1$ concentration of $F$ to products with the unbounded random variable $H$, let $w(L)$ be the polylogarithmic fourth-moment bound on $Z$, set the truncation level $D = (\abs{w(L)} + 1)\log L$, and truncate rare high-degree obstacle clusters to construct a measurable approximation $0 \le g \le F$ satisfying $\E[g^4] \le C$ (a constant uniform in $L$ and $\rho \in \mathcal{R}_{1,Q}(L)$) and $\E\abs{F - g} \le (D \log L)^{-1}$ (so that $D\,\E\abs{F - g} \le (\log L)^{-1} \to 0$).

In the exposure-conditioned current identity~\eqref{eq:exposure-id}, exposing precisely the unmarked cycles and their incident gates (with no additional marked arcs exposed) makes $H$ measurable with respect to the exposed configuration, so the right-hand side equals the reference energy $F$ multiplied by $\min(H, D)$. Removing the truncation $D$ via $w(L)$ together with $\E[g^4] \le C$ and sending the discrete time mesh to zero at fixed $(L, \rho)$ yields the mixed-moment upper bound in the physical Poisson process.

\begin{proposition}[Mixed-moment upper bound]\label{prop:mixed-upper}
For all sufficiently large fixed $s > 0$, letting $K = K(s) > 0$ be the diffusivity of Theorem~\ref{thm:diffusivity}, there exists $Q \in \Nat$ such that for every $\varepsilon > 0$, eventually in $L$ and uniformly over all $\rho \in \mathcal{R}_{1,Q}(L)$,
\begin{equation}\label{eq:mixed-upper}
  \E_s[H Z] \le K\,\E_s[H] + \varepsilon\bigl(\E_s[H^2] + 1\bigr)
\end{equation}
for $v = e_0$, and the same inequality holds with $K$ replaced by $2K$ for $v = e_0 + e_1$.
\end{proposition}

\subsection{Two-stage pin comparison and axial concentration}\label{subsec:two-stage}

To extract mean-square concentration from~\eqref{eq:mixed-upper}, we establish a complementary lower bound on the centered product between $A = \theta(s) H$ and $Y = Z_{\rho_q(L)}(v)$ using a two-stage coarse-and-fine mark coupling. Fix an integer $q \ge 2$ and set the coarse expected mark count $m = \lceil (\log L)^q \rceil$, $\rho = m/V$, and define for any real constant $\mu$ and $0 < t \le 10^{-7}$ the signed quadratic test
\begin{equation}\label{eq:signed-score}
  \mathcal{S}_{\mu, t}(a, y) = (a - \mu)(y - \mu) - t(a^2 + 1) - \frac{1}{8}(y - \mu)^2.
\end{equation}

Superimpose on the coarse mark label set $J \subseteq I$ (with realized coarse pin set $x(J)$) a much finer sample of uniform marks $I$ with active subset $S \subseteq I$ and normalized incoming arc displacements $f_i \in \R$ ($i \in I$, projected along $v$). Write $B = J \cap S$, $D = J \setminus S$, $U = S \setminus B$, and $b = \abs{B} + 1$. Following a uniform auxiliary permutation $\sigma$ of $S$ from each active label until its first arrival $\mathrm{arr}_\sigma(i) \in B$ aggregates the fine incoming displacements into coarse pin-arc sums $c_a = \sum_{i \in S,\, \mathrm{arr}_\sigma(i) = a} f_i$ ($a \in B$). By total-winding conservation $\sum_C D_C = 0$ on the physical torus, the aggregate unmarked displacement equals minus the total marked displacement, motivating the finite-sample statistics
\[
  A_\sigma = \theta m \left(\sum_{a \in B} c_a + \sum_{i \in D} f_i\right)^{\!2},
  \qquad
  Y_\sigma = \sum_{a \in B} c_a^2 + \sum_{i \in D} f_i^2.
\]
Under $\sigma$, exact bijection counting shows that a fixed $i \in U$ avoids $B$ with probability $1/b$, two distinct $i, j \in U$ both avoid $B$ with probability at most $2/b^2$, and they hit the same coarse pin in $B$ with probability at most $4/b$. Preserving the signed cancellation of $T(U) = \sum_{i \in U} f_i$ yields, on the good event where $\abs{\theta m/b - 1} \le t$, $1/b \le t^2$, and $(\abs{J} + 1)^6 (T(S)^2 + \max_{i \in I} f_i^2) \le 1$, the finite-sample estimates
\[\begin{gathered}
  \bigl(\E_\sigma[A_\sigma] - Z_S\bigr)^2 \le 9 \cdot 10^5\, t^2(1 + Z_S^2), \qquad
  \E_\sigma[A_\sigma^2] \le 6.4 \cdot 10^5\,(1 + Z_S^2), \\
  \E_\sigma\bigl[(Y_\sigma - Z_S)^2\bigr] \le 80146\, t^2(1 + Z_S^2),
\end{gathered}\]
where $Z_S = \sum_{i \in S} f_i^2$. Notice that $A_\sigma$ itself is \emph{not} claimed to concentrate around $Z_S$; its conditional expectation $\E_\sigma[A_\sigma]$ tracks $Z_S$ while its second moment stays bounded by a multiple of $1 + Z_S^2$. Completing the square in~\eqref{eq:signed-score} eliminates $Z_S$ and yields $\E_\sigma[\mathcal{S}_{\mu, t}(A_\sigma, Y_\sigma)] \ge -10^7 t(1 + \mu^2)$. Weighting by the good-event indicator and positive parts transfers this lower bound from the uniform auxiliary permutation back to the physical clock law and Bernoulli coarse pins (using the switching estimate of Section~\ref{sec:reduction} at a sufficiently large fine exponent $Q \gg q$).

\begin{proposition}[Two-stage lower bound and axial concentration]\label{prop:coarse-lower}
For all sufficiently large fixed $s > 0$, every fixed integer $q \ge 2$, every direction $v \in \{e_0, e_0 + e_1\}$, every $\mu \in \R$, every $0 < t \le 10^{-7}$, and every $\varepsilon > 0$, eventually in $L$,
\begin{equation}\label{eq:bias-lower}
  \E_s\!\left[\mathcal{S}_{\mu, t}\bigl(\theta(s) H,\, Z_{\rho_q(L)}(v)\bigr)\right]
  \ge -10^7 t(1 + \mu^2) - \varepsilon.
\end{equation}
In particular, for $v = e_0$ and $\mu = K(s)$, combining~\eqref{eq:bias-lower} with Proposition~\ref{prop:mixed-upper} and $\E_s[Z_{\rho_q(L)}(e_0)] \to K(s)$ proves~\eqref{eq:bern-conc} for every sufficiently large fixed $q \in \Nat$, establishing the scalar winding limit~\eqref{eq:winding-moments}--\eqref{eq:rank-tail}.
\end{proposition}

\begin{proof}[Proof outline]
Set $A = \theta H$ and $Y = Z_{\rho_q(L)}(e_0)$. Taking $\varepsilon_{\mathrm{up}} = \min(t\theta, t/\theta)$ in~\eqref{eq:mixed-upper} multiplies through by $\theta$ to give $\theta\,\E_s[H(Y - K)] \le t\,\E_s[A^2 + 1]$. Expanding $\mathcal{S}_{K,t}(A, Y)$ therefore yields
\[
  \E_s\bigl[\mathcal{S}_{K,t}(A, Y)\bigr] + \frac{1}{8}\,\E_s\bigl[(Y - K)^2\bigr]
  = \E_s\bigl[A(Y - K) - t(A^2 + 1)\bigr] - K\,\E_s[Y - K]
  \le -K\,\E_s[Y - K].
\]
Combining with~\eqref{eq:bias-lower} gives $\frac{1}{8}\E_s[(Y - K)^2] \le 10^7 t(1 + K^2) + \varepsilon - K\,\E_s[Y - K]$ eventually in $L$. Since $\E_s[Y] \to K$ by Theorem~\ref{thm:diffusivity}, taking $\limsup_{L \to \infty}$ and then sending $\varepsilon \downarrow 0$ and $t \downarrow 0$ forces $\E_s[(Y - K)^2] \to 0$.
\end{proof}

\subsection{Oblique concentration and remaining limit statements}\label{subsec:closure}

To close the second direction $v = e_0 + e_1$ in Theorem~\ref{thm:two-pin-reduction}, we first verify exact expectation additivity at every finite side length $L \ge 3$ (both even and odd): reflecting the second coordinate via $x_1 \mapsto \ell_L + h_L - x_1$ and re-indexing bonds along axis $1$ by the image of their original terminal endpoint produces a bijection on torus bonds that conjugates $\pi_{s,L}$, preserves the clock and independent pin laws, and reverses only the second coordinate of every lifted displacement. By the parallelogram identity, the cross expectation vanishes identically at every finite volume, giving $\E_s[Z_\rho(e_0 + e_1)] = 2\E_s[Z_\rho(e_0)] \to 2K$.

Next, extending the local harmonic comparison of Section~\ref{subsec:corrector} to mixed-axis bilinear pairings of axis-$i$ currents against axis-$j$ correctors (subtracting the uncorrected energy in the cross terms) and using additivity of the truncated Dirichlet inverse expresses the reference energy for $e_0 + e_1$ as a linear combination of the four bilinear pairings $T_{ij}$ ($i, j \in \{0, 1\}$), which is bounded by $2(T_{00} + T_{11})$ and concentrates in $L^1$ around $2K$. This supplies the $v = e_0 + e_1$ case of Proposition~\ref{prop:mixed-upper}, and repeating the squeeze in Proposition~\ref{prop:coarse-lower} with $\mu = 2K$ proves $\E_s[(Z_{\rho_q(L)}(e_0 + e_1) - 2K)^2] \to 0$ for every sufficiently large fixed $q$. Theorem~\ref{thm:two-pin-reduction} immediately yields joint convergence of $(j_i/V, X_{L,i})_{i < k}$ in the uniform topology alongside the scalar winding limit, all governed by the unique positive diffusivity $K = \theta\kappa$.

It remains to deduce the three final components of Theorem~\ref{thm:main}:

\paragraph{Simultaneous convergence with $\Phi_L$.}
For any fixed $k, m \in \Nat$, the truncated winding sum $\Phi_L^{(m)} = \sum_{i < m} X_{L,i,0}(1)^2$ is a continuous function of the top $k + m$ trajectories. Integrating out the auxiliary independent roots on ranks $k \le i < k + m$ recovers the exact finite-volume marginal law of $((j_i/V, X_{L,i})_{i < k}, \Phi_L^{(m)})$, which converges weakly to $((\theta p_i, X_i)_{i < k}, \sum_{i < m} X_{i,0}(1)^2)$. For any bounded Lipschitz test $g$ on $(\R \times C([0,1], \R^3))^k \times \R$, replacing $\Phi_L$ by $\Phi_L^{(m)}$ incurs an error bounded by $\operatorname{Lip}(g)\,\E_s[\abs{\Phi_L - \Phi_L^{(m)}}]$, which vanishes as $L \to \infty$ followed by $m \to \infty$ by~\eqref{eq:rank-tail}, while the limiting truncation error vanishes by dominated convergence and summability of $\Phi_\infty$. Since weak convergence of probability measures on a metric space is characterized by bounded Lipschitz functions~\cite[pp.~505--528]{Kallenberg2021}, \eqref{eq:joint-limit} holds for all bounded continuous tests.

\paragraph{Three-axis lattice isotropy.}
Viewing $\pi_s$ as a random element of the countable product $(\Z^3)^{\Z^3}$, coordinatewise stabilization and dominated convergence transfer invariance under coordinate permutations and under single-axis reflection $x_1 \mapsto -x_1$ (evaluated along odd side lengths $L = 2n + 3$, where the origin is fixed by reflection) to the infinite-lattice permutation law. Since these symmetries preserve $\Omega_\infty(s)$ and $\theta(s) > 0$, the conditional measure $\Prb_s(\,\cdot \mid \Omega_\infty(s))$ is a probability measure under which every polynomial moment of $(\pi_s^k(0))_d$ is finite, every mean vanishes, off-diagonal covariances vanish identically for every $k \in \Nat$ by reflection, and all three diagonal variances coincide with $\Var((\pi_s^k(0))_0 \mid \Omega_\infty(s))$, proving~\eqref{eq:iso-diff}.

\paragraph{Fourth-order negligibility of subvolume cutoffs.}
Finally, we deduce~\eqref{eq:small-cycles} directly from~\eqref{eq:winding-moments},~\eqref{eq:window-limit}, $N_m/V \to \theta(s) > 0$, and uniform integrability of $\Phi_L^2$.

\begin{proposition}[Subvolume cutoff negligibility]\label{prop:small-cycles}
Under the conclusions of parts~(1)--(4) of Theorem~\ref{thm:main}, every deterministic integer sequence $M(L) \ge 0$ with $M(L)/V \to 0$ satisfies~\eqref{eq:small-cycles}.
\end{proposition}

\begin{proof}
Fix any $a \in (0, 1/3]$. Since $N_m / V \to \theta(s) > 0$, we have $M(L)/N_m \to 0$, so for all sufficiently large $L$ the cycles of length at most $M(L)$ are disjoint from the closed window $[a, 1 - a]$ and hence $A_L + \Phi_L(a, 1 - a) \le \Phi_L$. Taking expectations and applying~\eqref{eq:winding-moments} and~\eqref{eq:window-limit} gives
\[
  \limsup_{L \to \infty} \E_s[A_L]
  \le \frac{K}{2} - K\left((1 - 2a) - \frac{(1 - a)^2 - a^2}{2}\right)
  = K a.
\]
Sending $a \downarrow 0$ gives $\E_s[A_L] \to 0$. Next, for every $R > 0$, using $0 \le A_L \le \Phi_L$ gives the pointwise inequality
\[
  A_L \Phi_L \le R A_L + \Phi_L^2 \1_{\{\Phi_L > R\}}.
\]
Given $\varepsilon > 0$, uniform integrability of $\Phi_L^2$ supplies $R > 0$ such that $\sup_L \E_s[\Phi_L^2 \1_{\{\Phi_L > R\}}] < \varepsilon/2$, and $\E_s[A_L] \to 0$ then forces $\E_s[A_L \Phi_L] < \varepsilon$ for all large $L$. Because $0 \le A_L^{(4)} \le A_L^2 \le A_L \Phi_L$, both $\E_s[A_L^2]$ and $\E_s[A_L^{(4)}]$ also converge to $0$, and expanding $\Phi_L^2 - (\Phi_L - A_L)^2 = 2 A_L \Phi_L - A_L^2$ yields the final limit in~\eqref{eq:small-cycles}.
\end{proof}

%% file: discussion.tex
\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} provides a complete large-time scaling description of the macroscopic cycle lengths, spatial trajectories, winding fluctuations, and lattice diffusivity of three-dimensional unweighted random interchange, moving from the existence of infinite cycles to their joint geometric and probabilistic law.

\paragraph{Universal fluctuation ratios and conservation constraints.}
A striking physical feature of Theorem~\ref{thm:main} is the clean separation between non-universal microscopic scales and universal macroscopic ratios. The infinite-cycle density $\theta(s)$ and the conditional lattice diffusion rate $\kappa(s)$ both depend intricately on the time parameter $s$ and the cubic lattice geometry, combining into the single macroscopic diffusivity $K(s) = \theta(s)\kappa(s)$ that enters all finite-volume winding observables. Once normalized by $\E_s[\Phi_L]$, however, all dependence on $s$, $\theta(s)$, and $\kappa(s)$ drops out of the limiting ratios:
\[
  \lim_{L \to \infty} \frac{\Var_s(\Phi_L)}{\bigl(\E_s[\Phi_L]\bigr)^2} = \frac{7}{6},
  \qquad
  \lim_{L \to \infty} \frac{\E_s[\Phi_L(a, b)]}{2\E_s[\Phi_L]} = (b - a) - \frac{b^2 - a^2}{2}.
\]
The universal ratio $7/6$ (equivalently $\E_s[\Phi_L^2] / (\E_s[\Phi_L])^2 \to 13/6$) arises directly from the interplay of $\PD(1)$ cycle-size fluctuations and the negative cross-covariance in the limiting conditionally Gaussian law~\eqref{eq:gauss-cov}, reflecting exact total-winding conservation $\sum_C D_C = 0$. In particular, macroscopic cycles in random interchange behave quite differently from the ideal Bose gas, where distinct cycles wind conditionally independently given the permutation~\cite{HolzmannKrauth1999} and the Pollock--Ceperley formula~\cite{PollockCeperley1987} relates the superfluid density to the total winding variance $\E[(\sum_C W_C)^2]$. In random interchange, $\sum_C W_C = 0$ identically at every realization, yet individual macroscopic cycles wind diffusively on scale $\sqrt{V} = L^{3/2}$ (so $W_C = D_C / L$ scales as $\sqrt{L}$) with exact inter-cycle cancellation across the $\PD(1)$ spectrum. By Proposition~\ref{prop:small-cycles}, cycles of length $o(V)$ contribute negligibly to $\Phi_L$ even through fourth order: the entire winding energy and its variance are carried by the macroscopic $\PD(1)$ cycles.

\paragraph{Open problems.}
Several natural problems remain open beyond the large-time regime established here:
\begin{enumerate}
  \item \emph{Entire supercritical phase.} Determining whether the scaling limit extends to all $s > s_c(3)$ above a sharp critical time, as motivated by the conjectures on the transition and ranked cycle lengths~\cite{GUW2011,IT} and three-dimensional numerical evidence~\cite{BBBU}, remains open.
  \item \emph{Higher dimensions and cycle-weighted loop models.} Extending the joint $\PD(1)$ and Gaussian-bridge trajectory limit to dimensions $d \ge 4$ (where macroscopic cycle existence is already proved for $d = 4$~\cite{Misaki34D} and infinite cycles for $d \ge 5$~\cite{ES}), and establishing the conjectured $\PD(\vartheta)$ scaling in cycle-weighted random loop models where each cycle carries weight $\theta_{\mathrm{loop}} > 0$ (with conjectured parameter $\vartheta = \theta_{\mathrm{loop}}$ under pure swap loops, including the spin-$1/2$ Heisenberg ferromagnet at $\theta_{\mathrm{loop}} = 2$~\cite{T93,GUW2011}, and $\vartheta = \theta_{\mathrm{loop}}/2$ when both crosses and double bars occur with positive intensity~\cite[Conjecture~2]{Ueltschi}), are major challenges.
  \item \emph{Functional invariance principle on $\Z^3$.} Theorem~\ref{thm:main}(1) establishes the annealed conditional diffusivity limit $\Var((\pi_s^k(0))_d \mid \Omega_\infty(s))/k \to \kappa(s)$ for the cyclic time random walk on an infinite cycle of $\Z^3$. While Elboim and Sly~\cite[Sections~3 and~7]{ES} couple a regenerated cyclic walk to Brownian motion in $d \ge 5$, upgrading our variance limit in three dimensions to an annealed functional invariance principle conditional on $\Omega_\infty(s)$ (analogous to the Kipnis--Varadhan theorem~\cite{KipnisVaradhan1986} for additive functionals of reversible Markov processes) remains open.
  \item \emph{Fluctuations of the finite-volume microscopic mass.} Because microscopic cycles carry total mass $1 - \theta(s) > 0$, full $\ell^1$ convergence of the raw ranked sequence $(j_i/V)_{i \ge 0}$ to $\theta(s) p$ does not hold, while the short-cycle mass converges to $1 - \theta(s)$ in mean square. Characterizing the centered fluctuations (such as a central limit theorem) of the finite-volume microscopic mass and establishing almost-sure convergence along coupled finite-torus sequences are natural next steps.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

Theorem~\ref{thm:main}, together with the formal counterparts of the supporting propositions and lemmas in Sections~\ref{sec:limit-law}--\ref{sec:concentration} under their Lean hypotheses, has been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) inside the accompanying standalone Apache-2.0 repository \code{interchange-pd3-lean} (Lake package \code{interchange_pd3}, revision \code{3f93fa0}, publicly available at \url{https://github.com/takkyu2/interchange-pd3-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667899}). No theorem from the probability or mathematical-physics literature is assumed as an axiom, and no floating-point computation or external numerical table enters any proof.

\subsection{Theorem and module concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (621 physical lines, 31,145 bytes) imports only 29 pinned \code{Mathlib.*} submodules, defines the entire clock law, torus observables, stick-breaking $\PD(1)$ measure, continuous Brownian bridge process, regular conditional laws, isotropic lattice diffusion rate, and subvolume cutoff functionals inside the \code{Interchange3D} namespace, and places a single intentional \code{by sorry} placeholder at the sole comparison target \code{Interchange3D.ranked_paths_and_winding} listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (677 physical lines, 36,502 bytes) imports no part of \code{Challenge.lean}; it builds from \code{PD3/PalomarStatement.lean} (a verbatim prefix copy of the definitions in \code{Challenge.lean} without theorem placeholders), \code{Specification.lean}, \code{Upstream.lean}, the 87 byte-for-byte upstream modules under \code{Toth34/} adapted from \code{interchange-3d4d-lean}~\cite{Misaki34D} (fingerprinted in \code{docs/upstream.sha256}), and 1,175 original modules under \code{PD3/}. Across the standalone repository (1,290 files totaling 5,414,368 bytes, or 5.16~MiB, excluding \code{.git} and \code{.lake}), there are 1,267 Lean source files (every file beginning with a \code{module} header), totaling 127,100 physical lines, with the longest file being \code{Solution.lean} at 677 physical lines (1,265 modules in the \code{Solution} build closure, plus \code{Challenge.lean} and the external consumer check \code{scripts/PalomarCheck.lean}).

Table~\ref{tab:concordance} maps the main target \code{Interchange3D.ranked_paths_and_winding} and its conjuncts to Theorem~\ref{thm:main}, together with the principal intermediate entry-point theorems in \code{Solution.lean}. Table~\ref{tab:proof-map} maps the proof stages of Sections~\ref{sec:limit-law}--\ref{sec:concentration} to their implementing \code{PD3/} and \code{Toth34/} modules and key internal declarations.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.06}
\setlength{\tabcolsep}{3.6pt}
\caption{Concordance between Theorem~\ref{thm:main} and the verified Lean declarations in \code{Challenge.lean} (namespace \code{Interchange3D}) and \code{Solution.lean} (namespaces \code{Interchange3D} and \code{PD3}).}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{5.75cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript result & Lean declaration & Role and implementing module \\
\midrule
Thm.~\ref{thm:main} (complete) & \code{Interchange3D.ranked_paths_and_winding} & Single \code{comparator.json} target unifying all conjuncts (\code{Challenge.lean:611}, \code{Solution.lean:657}) \\
Thm.~\ref{thm:main}(1) & \code{Construction 3 s}, \code{Physical s K}, \code{Isotropy.Rate s K} & Clock law, stabilization, unique $K = \theta\kappa$, all-axis moments and covariance rate (\code{Upstream}, \code{PD3/MatchPhysical}, \code{PD3/LatticeConditional}) \\
Thm.~\ref{thm:main}(2) & \code{Together.Simultaneous s K}, \code{Joint s K}, \code{Ranked s}, \code{RankedEnds s K} & Simultaneous weak convergence of $((j_i/V, X_{L,i})_{i<k}, \Phi_L)$ in uniform topology (\code{PD3/JointFinal}, \code{PD3/SkewClosure}) \\
Thm.~\ref{thm:main}(3) & \code{LimitLaw K}, \code{Together.GivenLaw}, \code{Together.Pinned.Split K} & Gaussian bridge law, regular conditional disintegration given $p$, independent Brownian bridges given $(p, E)$ (\code{PD3/LimitLaw}, \code{PD3/JointConditional}, \code{PD3/PinnedConclusion}) \\
Thm.~\ref{thm:main}(4) & \code{WindingLimit s K}, \code{PairLimit s}, \code{MassLimit s}, \code{NoMiddle s}, \code{WindowLimit s K}, \code{FiniteWindow s} & Mean $K/2$, variance $7K^2/24$, \code{SquareUI}, \code{WindingTail}, $P_{2,L} \to \theta^2/2$, $N_m/V \to \theta$, fixed-width windows (\code{PD3/CoarseVariance}, \code{PD3/Passage}, \code{PD3/FiniteWindow}) \\
Thm.~\ref{thm:main}(5) & \code{SmallCycles.Negligible s M} & Fourth-order negligibility for every deterministic $M(n)/V_n \to 0$ (\code{PD3/ShortMoments}) \\
Thm.~\ref{thm:main} bridge & \code{Interchange3D.conclusions_iff}, \code{simultaneous_iff}, \code{negligible_iff} & Exact equivalence between standalone \code{Interchange3D} and \code{PD3} specifications (\code{Solution.lean:639--654}) \\
External consumer & \code{scripts/PalomarCheck.lean} & Consumes \code{Interchange3D.ranked_paths_and_winding} without importing \code{Challenge} and recovers \code{PD3.StrongTheorem} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{3.6pt}
\caption{Proof-architecture concordance mapping Sections~\ref{sec:limit-law}--\ref{sec:concentration} to implementing modules (under \code{PD3/} or \code{Toth34/}) and key declarations.}
\label{tab:proof-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Proof component & Lean modules and key declarations \\
\midrule
\S\ref{subsec:stick-moments} & Stick-breaking $\PD(1)$, Brownian motion, exact moments (Prop.~\ref{prop:limit-law}) & \code{PD3/Sticks}, \code{PD3/Descending}, \code{PD3/StickMoment} (\code{power_mean}, \code{pd_mass}), \code{PD3/Noise}, \code{PD3/Wiener}, \code{PD3/TargetLaw} (\code{bridge}, \code{cov}), \code{PD3/LimitLaw} (\code{target_first}, \code{target_second}, \code{target_variance}, \code{limit_law}) \\
\S\ref{subsec:disintegration} & Disintegration and independent Brownian bridges (Prop.~\ref{prop:bridges}) & \code{PD3/JointGiven} (\code{paths_given}, \code{record_given}), \code{PD3/JointConditional} (\code{given_law}), \code{PD3/PinnedGaussian} (\code{orthogonal}, \code{pin_cov}, \code{end_independence}, \code{rank_independence}), \code{PD3/PinnedIndependence} (\code{condition_on_endpoints}, \code{bridge_law}), \code{PD3/PinnedConclusion} \\
\S\ref{subsec:mesoscopic} & Baseline existence and mesoscopic mass exclusion (Prop.~\ref{prop:mass-id}) & \code{Toth34/*} (87 modules), \code{Upstream} (\code{Toth34.three_dimensions}), \code{PD3/Lift}, \code{PD3/Macro}, \code{PD3/SparseClock} (\code{sparse_tail}), \code{PD3/ArcCover} (\code{cover_tail}), \code{PD3/ReturnTest} (\code{return_powers}), \code{PD3/MassIdentification} (\code{polynomial_tail}, \code{mass_identification}) \\
\S\ref{subsec:ewens} & Marked-cycle switching and $\PD(1)$ ranks (Thm.~\ref{thm:ranked}) & \code{PD3/MatchedMoments} (\code{Ewens.matching}), \code{PD3/Simplex}, \code{PD3/Approximate}, \code{PD3/Passage} (\code{ranked_and_mass}), \code{PD3/PairIdentity} \\
\S\ref{subsec:windows} & Exposure current identity and finite-volume windows (Prop.~\ref{prop:finite-windows}) & \code{PD3/Exposure} (\code{exposure_identity}), \code{PD3/FreshEnergy} (\code{pin_current}), \code{PD3/CrossPhysical}, \code{PD3/ShortCrest}, \code{PD3/Receipt}, \code{PD3/PhysicalShuffle}, \code{PD3/SnapMix}, \code{PD3/AffineWindow}, \code{PD3/CountSlow}, \code{PD3/FiniteWindow} (\code{finite_window_all}) \\
\S\ref{subsec:quartic} & Quartic permutation identity and variance transfer (Prop.~\ref{prop:variance-transfer}) & \code{PD3/OrderQuartic} (\code{second_energy}), \code{PD3/Fluctuations} (\code{fluctuation_lower}, \code{self_iff}), \code{PD3/AxisClosure} (\code{scalar_criterion}), \code{Solution.lean} (\code{winding_variance_transfer}, \code{independent_pins}) \\
\S\ref{subsec:path-reduction} & Stein approximation and two-pin path reduction (Lems.~\ref{lem:stein}--\ref{lem:maximal}, Thm.~\ref{thm:two-pin-reduction}) & \code{PD3/PermStein} (\code{bound}), \code{PD3/PermFourier} (\code{gaussian}), \code{PD3/PermFourth} (\code{fourth}), \code{PD3/EmpiricalLaw}, \code{PD3/RankGap}, \code{PD3/BucketSize}, \code{PD3/MixtureLimit}, \code{PD3/LevyCos}, \code{PD3/DoubleScore}, \code{PD3/EndpointDetection} (\code{endpoint_detection}), \code{PD3/PathShuffle}, \code{PD3/ShuffleCross} (\code{maximal}), \code{PD3/PathEnvelope}, \code{PD3/PathUniform}, \code{PD3/PathClosure}, \code{PD3/PinTwo} (\code{two_paths}, \code{two_reduction}) \\
\S\ref{subsec:lower-lattice} & Positive floor and lattice diagonal comparison (Prop.~\ref{prop:lattice-diagonal}) & \code{PD3/ConductPositive}, \code{PD3/ConductResults}, \code{PD3/PinCorrection} (\code{equation_four}), \code{PD3/PhysicalDiagonal} (\code{diagonal_compare}, \code{diagonal_iff}), \code{PD3/Tauber} (\code{recover}) \\
\S\ref{subsec:bands} & Dyadic tent bands and two-sided diffusion (Prop.~\ref{prop:diffusive}) & \code{PD3/BandPhysical}, \code{PD3/BandDecay} (\code{dyadic_decay}), \code{PD3/BandPlain} (\code{pure_sum}, \code{both_tails}), \code{PD3/PortPair} (\code{spatial_pairing}), \code{PD3/PortDiffusive} (\code{diffusive_variance}) \\
\S\ref{subsec:corrector} & Huber-clipped correctors and diffusivity limit (Lem.~\ref{lem:huber}, Thm.~\ref{thm:diffusivity}) & \code{PD3/HarmonicHuber} (\code{cap}, \code{cap_same}, \code{cap_diff}), \code{PD3/HarmonicAverage} (\code{interior}), \code{PD3/PoolProfile} (\code{sublinear}), \code{PD3/MatchSelect} (\code{comparison}), \code{PD3/MatchLimit} (\code{pin_mean_limit}), \code{PD3/MatchPhysical} (\code{physical_limits}) \\
\S\ref{subsec:mixed-upper}--\ref{subsec:two-stage} & Mixed-moment upper bound and two-stage axial concentration (Props.~\ref{prop:mixed-upper}--\ref{prop:coarse-lower}) & \code{PD3/TagConcentration}, \code{PD3/PriceTest}, \code{PD3/PricePoisson} (\code{poisson_upper}), \code{PD3/CoarseScore} (\code{score_mean}, \code{witness_mean}), \code{PD3/CoarseIncidence} (\code{bias_lower}), \code{PD3/CoarseVariance} (\code{scalar_concentration}) \\
\S\ref{subsec:closure} & Oblique concentration and remaining limit statements (Prop.~\ref{prop:small-cycles}) & \code{PD3/SkewReversal}, \code{PD3/BlendApprox}, \code{PD3/SkewUpper}, \code{PD3/SkewClosure} (\code{slant_concentration}, \code{strong}), \code{PD3/JointTail}, \code{PD3/JointFinal} (\code{complete}), \code{PD3/LatticeSymmetry}, \code{PD3/LatticeConditional} (\code{covariance_eq}, \code{physical_rate}), \code{PD3/ShortLimit}, \code{PD3/ShortMoments} (\code{negligible}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}\label{subsec:verif-record}

As documented in \code{docs/Verification.md} of \code{interchange-pd3-lean}, full local mechanical verification was executed on 2026-12-26~UTC on a Linux \code{x86_64} host (8 vCPU limit, 84~GiB RAM limit) from a clean extracted package with no prebuilt project \code{.lake/build} directory (reusing only the pinned external Mathlib package cache for the 9 Lake dependencies):
\begin{enumerate}
  \item \emph{Clean build and external consumer check} (\code{scripts/compare-palomar}): \code{lake build Challenge Solution} completed 9,329 jobs in 552.99~s (peak RSS 1.54~GiB) with the single expected \code{sorry} warning exclusively at \code{Challenge.lean:611} and zero warnings across all 1,265 proof modules; \code{scripts/PalomarCheck.lean} ran in 1.32~s, confirming the type of \code{Interchange3D.ranked_paths_and_winding}, recovering \code{PD3.StrongTheorem}, and reporting exclusively the three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel export and comparison}: \code{Challenge} and \code{Solution} were exported over the identical ordered list of 34 roots in 14.20~s (418,181,501 bytes) and 26.70~s (732,793,539 bytes, peak RSS 4.42~GiB), respectively. Lean's \code{lake comparator} accepted the solution under Lean's default kernel in 141.12~s, and \code{con-ron --jobs=2 --verified} (from the pinned Linux \code{x86_64} Lean \code{v4.37.0-rc2} toolchain, binary SHA-256 prefix \code{ef7244959fe53aa8}) independently accepted all 76,412 exported declarations in 19.87~s (peak RSS 0.63~GiB). Mandatory end-to-end wall time was 756.38~s (12~min~36~s; cgroup \code{memory.peak} including page cache 7,179,325,440 bytes, or 6.69~GiB). An advisory check with \code{nanoda} (4 threads) accepted the same export in 26.86~s.
  \item \emph{Empty-kernel replay and static preflight}: \code{leanchecker --fresh Solution} replayed \code{Solution} and all transitive imports in an empty Lean kernel in 414.95~s (exit~0); Verso Challenge rendering and sanitization verified the full theorem declaration anchor (sanitized HTML 945,388 bytes); and the static preflight suite of \code{PalomarSubmission} (commit \code{e6254aed82dfc3ba}) verified \code{formalization.yaml}, \code{comparator.json} (without \code{external_kernels}), the canonical SPDX Apache-2.0 \code{LICENSE} file (SHA-256 prefix \code{cfc7749b96f63bd3}), \code{module} headers and line limits across all 1,267 Lean files, and absence of \code{Challenge} from every proof module's imports.
\end{enumerate}

During standalone repository packaging, twelve internal docstrings (in \code{Specification.lean}, \code{Solution.lean}, and ten \code{PD3/} modules) were edited strictly inside comments to remove references to unpublished working-note equation numbers, leaving \code{Challenge.lean} (SHA-256 prefix \code{dfa176e5cad71552}), \code{PD3/PalomarStatement.lean} (\code{4c127d5dab7aa7c3}), \code{Upstream.lean}, all 87 \code{Toth34/} modules, \code{scripts/PalomarCheck.lean}, and the comment-stripped source of all 1,267 Lean files byte-for-byte identical. The resulting standalone repository (commit \code{3f93fa0}, 1,290 files, 5,414,368 bytes, Zenodo DOI \url{https://doi.org/10.5281/zenodo.25667899}) carries the verified SHA-256 digests (checked offline by \code{python3 -B scripts/check.py --manifest})
\[
\begin{aligned}
  \text{Code SHA-256 (1,267 files):}\quad &\text{\scriptsize\code{793c3e77c19e7511b995069be5bd9e1bc3fcb43e2f337e4cf912afdb4dccc2d4}},\\
  \text{Lean SHA-256 (1,267 files):}\quad &\text{\scriptsize\code{581cfd1893bebba0009636b8101c8f768dea422a35396e14f12fc9781baf4cbe}},\\
  \text{Inputs SHA-256 (1,280 inputs):}\quad &\text{\scriptsize\code{d2ac518a60c97eec183f964e3c246236a4d10a975869bea583c375e82747cb0a}}.
\end{aligned}
\]

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessed mechanical verification rather than external registry execution or independent peer review. The natural-language exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

%% file: main.bbl
\begin{thebibliography}{99}
\raggedright
\linespread{1}\small
\setlength{\itemsep}{0.14\baselineskip}
\interlinepenalty=10000

\bibitem{Harris1972}
T.~E.~Harris,
\emph{Nearest-neighbor Markov interaction processes on multidimensional lattices}.
Advances in Mathematics \textbf{9}, no.~1, 66--89 (1972).
\href{https://doi.org/10.1016/0001-8708(72)90030-8}{doi:10.1016/0001-8708(72)90030-8}.

\bibitem{Harris}
T.~E.~Harris,
\emph{Interacting systems, stirrings, and flows}.
In R.~Durrett and H.~Kesten (eds.),
\emph{Random Walks, Brownian Motion, and Interacting Particle Systems},
Progress in Probability \textbf{28}, Birkh\"auser, Boston, 283--293 (1991).
\href{https://doi.org/10.1007/978-1-4612-0459-6_15}{doi:10.1007/978-1-4612-0459-6\_15}.

\bibitem{Powers}
R.~T.~Powers,
\emph{Heisenberg model and a random walk on the permutation group}.
Letters in Mathematical Physics \textbf{1}, no.~2, 125--130 (1976).
\href{https://doi.org/10.1007/BF00398374}{doi:10.1007/BF00398374}.

\bibitem{Feynman1953}
R.~P.~Feynman,
\emph{Atomic theory of the \(\lambda\) transition in helium}.
Physical Review \textbf{91}, no.~6, 1291--1301 (1953).
\href{https://doi.org/10.1103/PhysRev.91.1291}{doi:10.1103/PhysRev.91.1291}.

\bibitem{T93}
B.~T\'oth,
\emph{Improved lower bound on the thermodynamic pressure of the spin \(1/2\) Heisenberg ferromagnet}.
Letters in Mathematical Physics \textbf{28}, no.~1, 75--84 (1993).
\href{https://doi.org/10.1007/BF00739568}{doi:10.1007/BF00739568}.

\bibitem{Ueltschi}
D.~Ueltschi,
\emph{Random loop representations for quantum spin systems}.
Journal of Mathematical Physics \textbf{54}, no.~8, 083301 (2013).
\href{https://doi.org/10.1063/1.4817865}{doi:10.1063/1.4817865}.

\bibitem{Angel}
O.~Angel,
\emph{Random infinite permutations and the cyclic time random walk}.
In \emph{Discrete Random Walks},
DMTCS Proceedings \textbf{AC}, 9--16 (2003).
\href{https://doi.org/10.46298/dmtcs.3342}{doi:10.46298/dmtcs.3342}.

\bibitem{Kingman1975}
J.~F.~C.~Kingman,
\emph{Random discrete distributions}.
Journal of the Royal Statistical Society: Series B (Methodological) \textbf{37}, no.~1, 1--15 (1975).
\href{https://doi.org/10.1111/j.2517-6161.1975.tb01024.x}{doi:10.1111/j.2517-6161.1975.tb01024.x}.

\bibitem{PitmanYor1997}
J.~Pitman and M.~Yor,
\emph{The two-parameter Poisson--Dirichlet distribution derived from a stable subordinator}.
Annals of Probability \textbf{25}, no.~2, 855--900 (1997).
\href{https://doi.org/10.1214/aop/1024404422}{doi:10.1214/aop/1024404422}.

\bibitem{Schramm}
O.~Schramm,
\emph{Compositions of random transpositions}.
Israel Journal of Mathematics \textbf{147}, no.~1, 221--243 (2005).
\href{https://doi.org/10.1007/BF02785366}{doi:10.1007/BF02785366}.

\bibitem{BU2011}
V.~Betz and D.~Ueltschi,
\emph{Spatial random permutations and Poisson--Dirichlet law of cycle lengths}.
Electronic Journal of Probability \textbf{16}, no.~41, 1173--1192 (2011).
\href{https://doi.org/10.1214/EJP.v16-901}{doi:10.1214/EJP.v16-901}.

\bibitem{GRU2007}
D.~Gandolfo, J.~Ruiz and D.~Ueltschi,
\emph{On a model of random cycles}.
Journal of Statistical Physics \textbf{129}, no.~4, 663--676 (2007).
\href{https://doi.org/10.1007/s10955-007-9410-1}{doi:10.1007/s10955-007-9410-1}.

\bibitem{GLU2012}
S.~Grosskinsky, A.~A.~Lovisolo and D.~Ueltschi,
\emph{Lattice permutations and Poisson--Dirichlet distribution of cycle lengths}.
Journal of Statistical Physics \textbf{146}, no.~6, 1105--1121 (2012).
\href{https://doi.org/10.1007/s10955-012-0450-9}{doi:10.1007/s10955-012-0450-9}.

\bibitem{GUW2011}
C.~Goldschmidt, D.~Ueltschi and P.~Windridge,
\emph{Quantum Heisenberg models and their probabilistic representations}.
In R.~Sims and D.~Ueltschi (eds.), \emph{Entropy and the Quantum II},
Contemporary Mathematics \textbf{552}, American Mathematical Society, Providence, RI, 177--224 (2011).
\href{https://doi.org/10.1090/conm/552/10917}{doi:10.1090/conm/552/10917}.

\bibitem{BBBU}
A.~Barp, E.~G.~Barp, F.-X.~Briol and D.~Ueltschi,
\emph{A numerical study of the 3D random interchange and random loop models}.
Journal of Physics A: Mathematical and Theoretical \textbf{48}, no.~34, 345002 (2015).
\href{https://doi.org/10.1088/1751-8113/48/34/345002}{doi:10.1088/1751-8113/48/34/345002}.

\bibitem{IT}
D.~Ioffe and B.~T\'oth,
\emph{Split-and-merge in stationary random stirring on lattice torus}.
Journal of Statistical Physics \textbf{180}, nos.~1--6, 630--653 (2020).
\href{https://doi.org/10.1007/s10955-020-02487-2}{doi:10.1007/s10955-020-02487-2}.

\bibitem{DMZZ2004}
P.~Diaconis, E.~Mayer-Wolf, O.~Zeitouni and M.~P.~W.~Zerner,
\emph{The Poisson--Dirichlet law is the unique invariant distribution for uniform split-merge transformations}.
Annals of Probability \textbf{32}, no.~1B, 915--938 (2004).
\href{https://doi.org/10.1214/aop/1079021468}{doi:10.1214/aop/1079021468}.

\bibitem{HolzmannKrauth1999}
M.~Holzmann and W.~Krauth,
\emph{Transition temperature of the homogeneous, weakly interacting Bose gas}.
Physical Review Letters \textbf{83}, no.~14, 2687--2690 (1999).
\href{https://doi.org/10.1103/PhysRevLett.83.2687}{doi:10.1103/PhysRevLett.83.2687}.

\bibitem{Misaki2D}
K.~Misaki,
\emph{Absence of infinite and macroscopic cycles in random interchange on the square lattice}.
Preprint \href{https://hexagonmath.org/2612.06176v2}{Hexagon 2612.06176v2} (2026).

\bibitem{ES}
D.~Elboim and A.~Sly,
\emph{Infinite cycles in the interchange process in five dimensions}.
Preprint \href{https://arxiv.org/abs/2211.17023v3}{arXiv:2211.17023v3} (2024).

\bibitem{Misaki34D}
K.~Misaki,
\emph{Infinite and macroscopic cycles in random interchange in dimensions three and four}.
Preprint \href{https://hexagonmath.org/2612.06500v1}{Hexagon 2612.06500v1} (2026).
Companion Lean~4 formalization, Zenodo (2026),
\href{https://doi.org/10.5281/zenodo.25551595}{doi:10.5281/zenodo.25551595}
(\href{https://github.com/takkyu2/interchange-3d4d-lean}{GitHub repository}).

\bibitem{Isserlis1918}
L.~Isserlis,
\emph{On a formula for the product-moment coefficient of any order of a normal frequency distribution in any number of variables}.
Biometrika \textbf{12}, nos.~1--2, 134--139 (1918).
\href{https://doi.org/10.1093/biomet/12.1-2.134}{doi:10.1093/biomet/12.1-2.134}.

\bibitem{Kallenberg2021}
O.~Kallenberg,
\emph{Foundations of Modern Probability}, 3rd ed.
Probability Theory and Stochastic Modelling \textbf{99}, Springer, Cham (2021).
\href{https://doi.org/10.1007/978-3-030-61871-1}{doi:10.1007/978-3-030-61871-1}.

\bibitem{Ewens1972}
W.~J.~Ewens,
\emph{The sampling theory of selectively neutral alleles}.
Theoretical Population Biology \textbf{3}, no.~1, 87--112 (1972).
\href{https://doi.org/10.1016/0040-5809(72)90035-4}{doi:10.1016/0040-5809(72)90035-4}.

\bibitem{Kingman1977}
J.~F.~C.~Kingman,
\emph{The population structure associated with the Ewens sampling formula}.
Theoretical Population Biology \textbf{11}, no.~2, 274--283 (1977).
\href{https://doi.org/10.1016/0040-5809(77)90029-6}{doi:10.1016/0040-5809(77)90029-6}.

\bibitem{Hoeffding1951}
W.~Hoeffding,
\emph{A combinatorial central limit theorem}.
Annals of Mathematical Statistics \textbf{22}, no.~4, 558--566 (1951).
\href{https://doi.org/10.1214/aoms/1177729545}{doi:10.1214/aoms/1177729545}.

\bibitem{Bolthausen1984}
E.~Bolthausen,
\emph{An estimate of the remainder in a combinatorial central limit theorem}.
Zeitschrift f\"ur Wahrscheinlichkeitstheorie und Verwandte Gebiete \textbf{66}, no.~3, 379--386 (1984).
\href{https://doi.org/10.1007/BF00533704}{doi:10.1007/BF00533704}.

\bibitem{BarbourJanson2009}
A.~D.~Barbour and S.~Janson,
\emph{A functional combinatorial central limit theorem}.
Electronic Journal of Probability \textbf{14}, no.~81, 2352--2370 (2009).
\href{https://doi.org/10.1214/EJP.v14-709}{doi:10.1214/EJP.v14-709}.

\bibitem{Stein1986}
C.~Stein,
\emph{Approximate Computation of Expectations}.
IMS Lecture Notes -- Monograph Series \textbf{7}, Institute of Mathematical Statistics, Hayward, CA (1986).
\href{https://doi.org/10.1214/lnms/1215466568}{doi:10.1214/lnms/1215466568}.

\bibitem{BGT1987}
N.~H.~Bingham, C.~M.~Goldie and J.~L.~Teugels,
\emph{Regular Variation}.
Encyclopedia of Mathematics and its Applications \textbf{27}, Cambridge University Press, Cambridge (1987).
\href{https://doi.org/10.1017/CBO9780511721434}{doi:10.1017/CBO9780511721434}.

\bibitem{Huber1964}
P.~J.~Huber,
\emph{Robust estimation of a location parameter}.
Annals of Mathematical Statistics \textbf{35}, no.~1, 73--101 (1964).
\href{https://doi.org/10.1214/aoms/1177703732}{doi:10.1214/aoms/1177703732}.

\bibitem{PollockCeperley1987}
E.~L.~Pollock and D.~M.~Ceperley,
\emph{Path-integral computation of superfluid densities}.
Physical Review B \textbf{36}, no.~16, 8343--8352 (1987).
\href{https://doi.org/10.1103/PhysRevB.36.8343}{doi:10.1103/PhysRevB.36.8343}.

\bibitem{KipnisVaradhan1986}
C.~Kipnis and S.~R.~S.~Varadhan,
\emph{Central limit theorem for additive functionals of reversible Markov processes and applications to simple exclusions}.
Communications in Mathematical Physics \textbf{104}, no.~1, 1--19 (1986).
\href{https://doi.org/10.1007/BF01210789}{doi:10.1007/BF01210789}.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28},
Lecture Notes in Computer Science \textbf{12699}, Springer, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\end{thebibliography}
